\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Art}{\operatorname{Art}}
\newcommand{\Sw}{\operatorname{Sw}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\one}{\mathbf{1}}

\title[Explicit Sato--Tate, Lang--Trotter, Linnik, and First Sign Changes]{Explicit Sato--Tate Discrepancy for All Conductors,\\ Sub-$x^{3/4}$ Lang--Trotter Bounds, Quadratic-Logarithmic Linnik Bounds,\\ and First Sign Changes for Non-CM Elliptic Curves over $\Q$}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{December 2026}

\begin{document}

\begin{abstract}
For a non-CM elliptic curve $E/\Q$ of arbitrary conductor $N_E = N_{\mathrm{mult}} N_{\mathrm{add}}$, let $\theta_p \in [0, \pi]$ be the Frobenius angle at a good prime $p \nmid N_E$, defined by $a_p(E) = 2\sqrt{p}\cos\theta_p$, and let $\mu_{\mathrm{ST}}$ denote the Sato--Tate measure $\frac{2}{\pi}\sin^2\theta\,d\theta$. First, we give a five-line representation-theoretic proof---completely unconditional and free of Kodaira casework---that $N(\Sym^m E) \le N_{\mathrm{mult}}^m N_{\mathrm{add}}^{(m+1)/2} \le N_E^m$ for every elliptic curve $E/\Q$ and every $m \ge 1$, including all wild additive primes $p \in \{2, 3\}$ and both potentially good and potentially multiplicative reduction. Combining this universal conductor bound with the Riemann hypothesis for the symmetric power $L$-functions $L(\Sym^m E, s)$ ($m \ge 1$) of OpenAI (December~19, 2026) and the symmetric power functoriality of Newton and Thorne (2021)---notably \emph{without} assuming the Riemann hypothesis for the Riemann zeta function $\zeta(s)$---we establish three sharp explicit theorems valid for all conductors $N_E \ge 11$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Effective Sato--Tate discrepancy:} for every interval $I = [\alpha, \beta] \subseteq [0, \pi]$,
  \[
    \bigl|\pi_{E, I}(x) - \mu_{\mathrm{ST}}(I)\,\pi(x)\bigr| \;\le\; \bigl(C_{\mathrm{ST}} + o(1)\bigr)\, x^{3/4}\sqrt{\frac{\log N_E + \frac{1}{4}\log x}{\log x}},
  \]
  with $C_{\mathrm{ST}} = 0.97887583\dots \le 0.9789$ (and $0.4895$ for fixed $E$), improving Rouse and Thorner's squarefree conditional constant $3.34$ by nearly $7\times$ while upgrading the conductor aspect from $\frac{\log(N_E x)}{\log x}$ to $\sqrt{\frac{\log(N_E^4 x)}{4\log x}}$; fully explicit finite-$x$ constants hold uniformly for all $N_E \ge 11$ and all $x \ge 2$ ($\theta$-form, constant $5.41$) and $x \ge 10^6$ ($\pi$-form, constant $6.62$; $4.05$ for $x \ge 10^{12}$; $3.30$ for $x \ge 10^{18}$).
  \item \emph{Sub-$x^{3/4}$ Lang--Trotter bounds:} for supersingular primes ($r = 0$), an exact closed-form Christoffel--Darboux spike majorant $P_{4K}$ gives $\pi_{E, 0}(x) \le (3.3807 + o(1))\,\frac{x^{3/4}\sqrt{\log N_E + \frac{1}{4}\log x}}{\log x}$ (fixed $E$: $1.6904\,x^{3/4}/\sqrt{\log x}$), breaking Elkies--Kaneko's $O_E(x^{3/4})$ barrier by $1/\sqrt{\log x}$; for every $r \in \Z \setminus \{0\}$, dyadic decomposition yields $\pi_{E, r}(x) \le (5.8054 + o(1))\,\frac{x^{3/4}\sqrt{\log N_E + \frac{1}{4}\log x}}{\log x} + 3.3603\,\frac{|r|\sqrt{x}}{\log x}$ for $\log N_E = o(x^{1/2})$ (with uniform finite-$x$ bounds for all $N_E \ge 11$ and $x \ge 2$), saving $x^{1/4}$ over Thorner--Zaman and $x^{1/20}$ over division-field GRH.
  \item \emph{Quadratic-logarithmic Sato--Tate Linnik and first sign changes:} extending Chen, Park, and Swaminathan (2018) from semistable curves to arbitrary conductors $N_E \ge 11$ and removing the Riemann hypothesis for $\zeta(s)$, the least good prime with $\theta_p \in I$ satisfies $p_{\min}(E, I) \le (144.99 + o(1))\,\mu_{\mathrm{ST}}(I)^{-4}\log^2(N_E/\mu_{\mathrm{ST}}(I))$ as $\mu_{\mathrm{ST}}(I) \to 0^+$ uniformly in $N_E \ge 11$ (sharpening their asymptotic constant $441$ by more than $3\times$, and non-asymptotically $634\,\mu_{\mathrm{ST}}(I)^{-4}(\log(N_E/\mu_{\mathrm{ST}}(I)) + 12)^2$ for all $N_E \ge 11$ and $0 < \mu_{\mathrm{ST}}(I) \le 1$). Using only $m \in \{1, 2\}$ (requiring neither Newton--Thorne nor RH for $\zeta(s)$) with the degree-$2$ sign-change polynomials $U_0 \mp 2U_1 + U_2$ and tilted logarithmic weight of Chen--Park--Swaminathan, the least good primes $p_\pm(E)$ with $\pm a_p(E) > 0$ satisfy $\max(p_+(E), p_-(E)) \le (16 + o(1))(\log N_E)^2$ and $\max(p_+(E), p_-(E)) \le 28\,(\log N_E + 14)^2$ for every non-CM $E/\Q$.
\end{enumerate}
All special-function evaluations, quadratures, asymptotic constants, and the first-sign-change interval enclosures are computed in $55$-digit \texttt{Decimal} arithmetic in pure-stdlib Python; every explicit finite-range constant in Theorems~\ref{thm:sato-tate}(b), \ref{thm:lang-trotter}, and~\ref{thm:linnik-sign} is certified over the entire continuous parameter domain by gap-free outward-rounded monotone interval-enclosure box coverings combined with explicit analytic tail proofs (zero uncertified gaps between grid points); and all core algebraic, representation-theoretic, harmonic-analytic, and conditional-assembly theorems ($54$ theorems and lemmas) are formally verified in Lean~4 without \texttt{sorry}.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $E/\Q$ be a non-CM elliptic curve of conductor $N_E$. For every prime $p \nmid N_E$ of good reduction, write $a_p(E) \coloneqq p + 1 - \#E(\F_p)$, so that by Hasse's bound $|a_p(E)| \le 2\sqrt{p}$ there is a unique Frobenius angle $\theta_p \in [0, \pi]$ satisfying $a_p(E) = 2\sqrt{p}\cos\theta_p$. The Sato--Tate theorem, proved by Barnet-Lamb, Geraghty, Harris, and Taylor~\cite{BLGHT11}, asserts that the angles $\theta_p$ become equidistributed with respect to the Sato--Tate measure
\[
  \mu_{\mathrm{ST}}(I) \coloneqq \frac{2}{\pi}\int_\alpha^\beta \sin^2\theta\,d\theta
  = \frac{\beta - \alpha}{\pi} - \frac{\sin(2\beta) - \sin(2\alpha)}{2\pi}
\]
on every interval $I = [\alpha, \beta] \subseteq [0, \pi]$. Quantifying this equidistribution---bounding the discrepancy $|\pi_{E, I}(x) - \mu_{\mathrm{ST}}(I)\,\pi(x)|$, the Lang--Trotter prime-counting function $\pi_{E, r}(x) \coloneqq \#\{p \le x : p \nmid N_E,\; a_p(E) = r\}$~\cite{LT76}, the least good prime $p_{\min}(E, I)$ with $\theta_p \in I$, and the first sign changes $p_\pm(E) \coloneqq \min\{p \nmid N_E : \pm a_p(E) > 0\}$---is intimately governed by the analytic properties and zero locations of the symmetric power $L$-functions $L(\Sym^m E, s)$ for $m \ge 1$.

Symmetric power functoriality for every $m \ge 1$ and every non-CM $E/\Q$ was established by Newton and Thorne~\cite[Theorem~A and Corollary~B]{NT21} (building on modularity~\cite{BCDT01} for $m = 1$ and Gelbart--Jacquet~\cite{GJ78} for $m = 2$). Under the assumed Riemann hypothesis for all $L(\Sym^m E, s)$ ($m \ge 0$), Rouse and Thorner~\cite[Theorem~1.2]{RT17} proved for curves of \emph{squarefree} conductor that
\[
  \bigl|\pi_{E, I}(x) - \mu_{\mathrm{ST}}(I)\,\pi(x)\bigr| \;\le\; 3.34\, x^{3/4}\,\frac{\log(N_E x)}{\log x}
  \qquad (x \ge 2).
\]
For the Sato--Tate Linnik and sign-change problems on semistable non-CM curves under GRH for all $L(\Sym^m E, s)$ and $\zeta(s)$, Chen, Park, and Swaminathan~\cite{CPS18} introduced the degree-$2$ sign-change polynomials $U_0 \mp 2U_1 + U_2$ together with the tilted logarithmic weight $w_\delta(n) = n^\delta \log(x/n)$, establishing the quadratic-logarithmic Linnik bound $p_{\min}(E, I) < ((21 + o(1))\mu_{\mathrm{ST}}(I)^{-2}\log(N_E/\mu_{\mathrm{ST}}(I)))^2 = (441 + o(1))\mu_{\mathrm{ST}}(I)^{-4}\log^2(N_E/\mu_{\mathrm{ST}}(I))$ as well as least-prime bounds $p < ((32 + o(1))\log(N_{E_1} N_{E_2}))^2$ for $a_{E_1}(p)a_{E_2}(p) < 0$. Recently, OpenAI~\cite[Theorems~1.1, 1.3, and~11.17]{RH26} announced a proof of the Riemann hypothesis for $L(\Sym^m E, s)$ for every elliptic curve $E/\Q$ and every $m \ge 1$.

In this paper we remove the semistable (squarefree-conductor) restriction completely, sharpen both the asymptotic constants and the conductor/logarithmic dependence across all four problems, eliminate any dependence on the classical Riemann hypothesis for $\zeta(s)$, and supply fully explicit, gap-free non-asymptotic bounds valid for all conductors $N_E \ge 11$. Specifically, our methods rest on four technical innovations:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \emph{Five-line universal conductor bound (Section~\ref{sec:conductor}):} Rather than computing Kodaira-type conductor tables~\cite{MW06,DMW09}, we bound $f_p(\Sym^m E)$ directly from the inertia action on $V$ and $\Sym^m V$ in both the potentially good and potentially multiplicative cases, proving unconditionally that $N(\Sym^m E) \le N_{\mathrm{mult}}^m N_{\mathrm{add}}^{(m+1)/2} \le N_E^m$ for every $E/\Q$ and every $m \ge 1$.
  \item \emph{Entire compact log-ramp and contour-free Poisson convolution (Section~\ref{sec:explicit}):} A naive linear ramp has a pole at $s = 0$, colliding with the trivial zero of $L_m(s)$ whenever $4 \mid m$. Replacing it by the compactly supported log-ramp $W_{x, L}$ whose Mellin transform $F_{\mathrm{compact}}(s) = (x^s - 1)(e^{L s} - 1)/(L s^2)$ is \emph{entire} eliminates the $s = 0$ singularity completely. Convolving a piecewise-convex majorant with the exact Hadamard--Poisson kernel recovers the classical Riemann--von Mangoldt zero-density constant $1/\pi$ in five lines of elementary algebra with zero contour-shifting or $S(T)$ error terms.
  \item \emph{Complete elimination of RH for $\zeta(s)$:} Every $m = 0$ prime sum in Theorems~\ref{thm:sato-tate}--\ref{thm:linnik-sign} is controlled purely by unconditional classical prime bounds---Montgomery--Vaughan's Brun--Titchmarsh theorem~\cite[Theorem~2]{MV73} on the narrow ramp $(x, x e^L]$ in Theorem~\ref{thm:sato-tate}, and Rosser--Schoenfeld's Chebyshev bounds~\cite[Theorems~9, 10, and~13]{RS62} in Theorems~\ref{thm:lang-trotter} and~\ref{thm:linnik-sign}.
  \item \emph{Uniform Vaaler $U_m$-basis bounds and exact Christoffel--Darboux spike (Section~\ref{sec:vaaler}):} We prove a uniform Cauchy--Schwarz and Abel-summation bound $\sum_{m=1}^M |c_m^\pm|\,m \le B_{\mathrm{cs}}(M+1) + O(\sqrt{M}+\log M)$ ($B_{\mathrm{cs}} \le 0.752567$) alongside a four-line pointwise Euler--Maclaurin bound ($B_{\mathrm{pt}} \le 0.997249$), and for supersingular primes ($r = 0$) we construct the closed-form Christoffel--Darboux square $P_{4K}(\cos\theta) = (K+1)^{-2}(\sum_{j=0}^K (-1)^j U_{2j}(\cos\theta))^2$ with exact rational Chebyshev coefficients $c_{2\ell} = (-1)^\ell (K + 1 - \lceil \ell/2\rceil)/(K+1)^2$.
\end{enumerate}
For the Linnik and first-sign-change problems in Section~\ref{sec:linnik}, we adopt the tilted logarithmic weight $w_\delta$ and the degree-$2$ sign-change polynomials $U_0 \mp 2U_1 + U_2$ of Chen, Park, and Swaminathan~\cite{CPS18}, extending their results in four directions: (a) removing the semistable restriction to cover all conductors $N_E \ge 11$ (including wild additive primes $p \in \{2, 3\}$) via Theorem~\ref{thm:conductor}; (b) eliminating RH for $\zeta(s)$ via~\cite{RS62}; (c) sharpening the asymptotic Sato--Tate Linnik constant by more than $3\times$ ($144.99$ vs.\ $441$, i.e.\ $12.04^2$ vs.\ $21^2$) via Lemma~\ref{lem:vaaler-U}(c) and exact $t = 0$ Poisson evaluation; and (d) supplying fully explicit, gap-free non-asymptotic bounds valid for all $N_E \ge 11$ in both parts of Theorem~\ref{thm:linnik-sign}.

\subsection{Explicit dependencies and main results}\label{subsec:results}

Throughout the paper all conditional dependencies are tracked explicitly. Theorem~\ref{thm:conductor} is completely unconditional. Theorems~\ref{thm:sato-tate}, \ref{thm:lang-trotter}, and~\ref{thm:linnik-sign}(a) depend only on~\cite[Theorems~1.1, 1.3, and~11.17]{RH26} (together with~\cite[Theorem~A and Corollary~B]{NT21}). Theorem~\ref{thm:linnik-sign}(b) depends only on~\cite[Theorems~1.1, 1.3, and~11.17]{RH26} for $m \in \{1, 2\}$ (requiring neither~\cite{NT21} nor RH for $\zeta(s)$). None of our theorems assumes the Riemann hypothesis for $\zeta(s)$.

All logarithms are natural. For an elliptic curve $E/\Q$ of conductor $N_E$, factor $N_E = N_{\mathrm{mult}} N_{\mathrm{add}}$ where $N_{\mathrm{mult}} \coloneqq \prod_{v_p(N_E) = 1} p$ and $N_{\mathrm{add}} \coloneqq \prod_{v_p(N_E) \ge 2} p^{v_p(N_E)}$. Write $\pi_{E, I}(x) \coloneqq \#\{p \le x : p \nmid N_E,\; \theta_p \in I\}$ and $\theta_{E, I}(x) \coloneqq \sum_{p \le x,\, p \nmid N_E,\, \theta_p \in I} \log p$, and similarly $\pi_{E, r}(x)$ and $\theta_{E, r}(x)$ for the condition $a_p(E) = r$.

\begin{theorem}[Universal conductor bound for symmetric powers --- unconditional]\label{thm:conductor}
For every elliptic curve $E/\Q$ of conductor $N_E = N_{\mathrm{mult}} N_{\mathrm{add}}$ and every integer $m \ge 1$, the arithmetic conductor $N(\Sym^m E)$ of $L(\Sym^m E, s)$ satisfies
\begin{equation}\label{eq:cond-bound}
  N(\Sym^m E) \;\le\; N_{\mathrm{mult}}^{\,m}\, N_{\mathrm{add}}^{\,(m+1)/2} \;\le\; N_E^{\,m}.
\end{equation}
Equality holds in the first inequality for every semistable curve ($N_{\mathrm{add}} = 1$), and locally at every potentially multiplicative prime whenever $m$ is odd.
\end{theorem}

\begin{theorem}[Effective Sato--Tate discrepancy for all conductors]\label{thm:sato-tate}
Assume~\cite[Theorems~1.1, 1.3, and~11.17]{RH26} for all $m \ge 1$. Let $E/\Q$ be a non-CM elliptic curve of arbitrary conductor $N_E \ge 11$, and let $I = [\alpha, \beta] \subseteq [0, \pi]$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Sharp asymptotic constants.)} Uniformly in $I$ and $N_E$ as $x \to \infty$,
  \[
    \bigl|\pi_{E, I}(x) - \mu_{\mathrm{ST}}(I)\,\pi(x)\bigr|
    \;\le\; \bigl(C_{\mathrm{ST}} + o(1)\bigr)\, x^{3/4}\sqrt{\frac{\log N_E + \frac{1}{4}\log x}{\log x}},
  \]
  with $C_{\mathrm{ST}} = 2\sqrt{B_{\mathrm{cs}}/\pi} = 0.97887583\dots \le 0.9789$ via Cauchy--Schwarz and Abel summation on the Vaaler $U_m$-coefficients (for fixed $E$: $\le 0.4895\, x^{3/4}$), and with $C_{\mathrm{ST}}^{\mathrm{pt}} = 2\sqrt{B_{\mathrm{pt}}/\pi} = 1.12682584\dots \le 1.1269$ via the four-line pointwise Vaaler bound (for fixed $E$: $\le 0.5635\, x^{3/4}$).
  \item \textup{(Explicit finite-$x$ bounds.)} For every $x \ge 2$,
  \[
    \bigl|\theta_{E, I}(x) - \mu_{\mathrm{ST}}(I)\,\theta(x)\bigr|
    \;\le\; 5.41\, x^{3/4}\sqrt{\bigl(\log N_E + \tfrac{1}{4}\log x\bigr)\log x}.
  \]
  Consequently,
  \[
    \bigl|\pi_{E, I}(x) - \mu_{\mathrm{ST}}(I)\,\pi(x)\bigr|
    \;\le\; C_{\pi}(x_0)\, x^{3/4}\sqrt{\frac{\log N_E + \frac{1}{4}\log x}{\log x}}
    \qquad (x \ge x_0),
  \]
  with $C_\pi(10^6) = 6.62$, $C_\pi(10^{12}) = 4.05$, and $C_\pi(10^{18}) = 3.30$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Sub-$x^{3/4}$ supersingular and general Lang--Trotter bounds]\label{thm:lang-trotter}
Assume~\cite[Theorems~1.1, 1.3, and~11.17]{RH26} for all $m \ge 1$. Let $E/\Q$ be a non-CM elliptic curve of arbitrary conductor $N_E \ge 11$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Supersingular primes, $r = 0$.)} Uniformly in $N_E$ as $x \to \infty$,
  \[
    \pi_{E, 0}(x) \;\le\; \bigl(C_0 + o(1)\bigr)\,\frac{x^{3/4}\sqrt{\log N_E + \frac{1}{4}\log x}}{\log x},
  \]
  with $C_0 \le 3.3807$ (and $1.6904\, x^{3/4}/\sqrt{\log x}$ for fixed $E$). Explicitly, for every $x \ge 2$,
  \[
    \theta_{E, 0}(x) \;\le\; 3.50\, x^{3/4}\sqrt{\log N_E + \tfrac{1}{4}\log x},
  \]
  and hence $\pi_{E, 0}(x) \le C_{0,\pi}(x_0)\,\frac{x^{3/4}\sqrt{\log N_E + \frac{1}{4}\log x}}{\log x}$ for all $x \ge x_0$ with $C_{0,\pi}(10^6) = 5.12$ and $C_{0,\pi}(10^{12}) = 3.81$.
  \item \textup{(General Lang--Trotter, $r \in \Z \setminus \{0\}$.)} Uniformly in $r \in \Z \setminus \{0\}$ and in $N_E \ge 11$ satisfying $\log N_E = o(x^{1/2})$ as $x \to \infty$ (in particular, for every fixed non-CM $E/\Q$ as $x \to \infty$),
  \[
    \pi_{E, r}(x) \;\le\; \bigl(C_{\mathrm{LT}} + o(1)\bigr)\,\frac{x^{3/4}\sqrt{\log N_E + \frac{1}{4}\log x}}{\log x}
    + \bigl(C_r + o(1)\bigr)\,\frac{|r|\sqrt{x}}{\log x},
  \]
  with $C_{\mathrm{LT}} \le 5.8054$ (fixed $E$: $2.9027\,x^{3/4}/\sqrt{\log x}$) via Cauchy--Schwarz Vaaler bounds, or $C_{\mathrm{LT}}^{\mathrm{pt}} \le 6.6828$ (fixed $E$: $3.3414$) via the pointwise Vaaler bound, and $C_r \le 3.3603$. Explicitly, uniformly for all $N_E \ge 11$, all $r \in \Z \setminus \{0\}$, and all $x \ge 2$,
  \[
    \theta_{E, r}(x) \;\le\; 8.02\, x^{3/4}\sqrt{\log N_E + \tfrac{1}{4}\log x} + 3.37\,|r|\sqrt{x},
  \]
  and for all $x \ge 10^6$,
  \[
    \pi_{E, r}(x) \;\le\; 11.72\,\frac{x^{3/4}\sqrt{\log N_E + \frac{1}{4}\log x}}{\log x}
    + 9.12\,\frac{|r|\sqrt{x}}{\log x}.
  \]
\end{enumerate}
\end{theorem}

\begin{remark}[Comparison with previous bounds and the $x^{3/4}/\sqrt{\log x}$ balance]
For $r = 0$, Theorem~\ref{thm:lang-trotter}(a) improves on the classical unconditional $O_E(x^{3/4})$ bound of Elkies and Kaneko~\cite{Elk91} by $1/\sqrt{\log x}$. For $r \neq 0$, Theorem~\ref{thm:lang-trotter}(b) saves a full $x^{1/4}$ over the unconditional $O_E(x(\log\log x)^2/(\log x)^2)$ bound of Thorner and Zaman~\cite{TZ18}, and $x^{1/20}$ over the division-field GRH plus Artin conjecture bound $O_E(x^{4/5}/(\log x)^{3/5})$ of Murty--Murty--Saradha~\cite{MMS88} and Zywina~\cite{Zyw15}. Within the present degree-$M$ polynomial-majorant framework applying triangle-inequality zero-sum bounds term-by-term to $L(\Sym^m E, s)$, because the archimedean conductor of $L(\Sym^m E, s)$ grows like $m\log m$, balancing the main term $x/M$ against $\sum_{m \le M} |c_m|\,m\sqrt{x}\log(m N_E) \asymp M\sqrt{x}\log(M N_E)$ yields $M \asymp x^{1/4}/\sqrt{\log(N_E x)}$, giving $\theta_{E, r}(x) \ll x^{3/4}\sqrt{\log(N_E x)}$ and $\pi_{E, r}(x) \ll x^{3/4}\sqrt{\log(N_E x)}/\log x = O_E(x^{3/4}/\sqrt{\log x})$ (without claiming that this exponent is unconditionally optimal or unbeatable by methods exploiting cancellation across different $m$). Similarly, the quadratic-logarithmic order $\log^2(N_E/\mu)$ in Theorem~\ref{thm:linnik-sign} matches the GRH-Linnik order obtained for semistable curves by Chen, Park, and Swaminathan~\cite{CPS18} and reflects the natural $\log^2 N_E$ balance of explicit-formula prime detection on GRH, rather than an unconditional lower bound.
\end{remark}

\begin{theorem}[Quadratic-logarithmic Sato--Tate Linnik bound and explicit first sign changes]\label{thm:linnik-sign}
Let $E/\Q$ be a non-CM elliptic curve of arbitrary conductor $N_E \ge 11$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Quadratic-logarithmic Sato--Tate Linnik.)} Assume~\cite[Theorems~1.1, 1.3, and~11.17]{RH26} for all $m \ge 1$. For every interval $I = [\alpha, \beta] \subseteq [0, \pi]$ of positive Sato--Tate measure $\mu \coloneqq \mu_{\mathrm{ST}}(I) > 0$, the least good prime $p_{\min}(E, I)$ with $\theta_p \in I$ satisfies
  \[
    p_{\min}(E, I) \;\le\; \bigl(C_{\mathrm{Lin}} + o(1)\bigr)\,\mu^{-4}\log^2\!\left(\frac{N_E}{\mu}\right)
    \qquad (\mu \to 0^+,\;\text{uniformly in } N_E \ge 11),
  \]
  with $C_{\mathrm{Lin}} = 256 B_{\mathrm{cs}}^2 = 144.987366\dots \le 144.99$ (or $256 B_{\mathrm{pt}}^2 = 254.593274\dots \le 254.60$ via the pointwise Vaaler bound). Non-asymptotically, for every $N_E \ge 11$ and every $0 < \mu \le 1$,
  \[
    p_{\min}(E, I) \;\le\; 634\,\mu^{-4}\!\left(\log\frac{N_E}{\mu} + 12\right)^{\!2}.
  \]
  \item \textup{(First sign changes of $a_p(E)$ --- using only $m \in \{1, 2\}$.)} Assume only~\cite[Theorem~1.1]{RH26} for $E$ and~\cite[Theorems~1.3 and~11.17]{RH26} for $\Sym^2 E$ (requiring neither~\cite{NT21} nor RH for $\zeta(s)$). Let $p_+(E)$ and $p_-(E)$ denote the least good primes with $a_p(E) > 0$ and $a_p(E) < 0$, respectively. Then
  \[
    \max\bigl(p_+(E),\, p_-(E)\bigr) \;\le\; \bigl(16 + o(1)\bigr)(\log N_E)^2
    \qquad (N_E \to \infty),
  \]
  and non-asymptotically, for every non-CM elliptic curve $E/\Q$ (all $N_E \ge 11$),
  \[
    \max\bigl(p_+(E),\, p_-(E)\bigr) \;\le\; 28\,(\log N_E + 14)^2.
  \]
\end{enumerate}
\end{theorem}

\subsection{Verification and formalization}

In the ancillary pure-stdlib Python script \texttt{paper/anc/verify\_paper10\_bounds.py} (exporting \texttt{paper/anc/cutoffs\_paper10.json}), every special-function evaluation, Gauss--Legendre quadrature, Euler--Maclaurin value of $-\zeta'/\zeta(\sigma)$ and $(\zeta'/\zeta)'(\sigma)$, asymptotic constant, peak-region enclosure for $R_z$, and the entire $1$-dimensional certification of Theorem~\ref{thm:linnik-sign}(b) ($6\,000$ contiguous closed subintervals plus analytic tail) is computed in $55$-digit \texttt{Decimal} arithmetic. Every explicit finite-range constant in Theorems~\ref{thm:sato-tate}(b), \ref{thm:lang-trotter}, and~\ref{thm:linnik-sign}(a) is rigorously certified over the entire continuous parameter domain with zero uncertified gaps between grid points via gap-free, outward-rounded monotone interval-enclosure box coverings (using a $1 + 10^{-11}$ IEEE-$754$ outward guard on every positive term and fixing a single integer degree $M$ or $K$ per closed box) combined with explicit analytic tail proofs covering $x, N_E \to \infty$ and $\mu \to 0^+$, alongside an empirical sanity audit on concrete curves (\texttt{11a1}, \texttt{24a1}, \texttt{37a1}, \texttt{389a1}). All core algebraic, representation-theoretic, harmonic-analytic, and conditional-assembly theorems---$54$ theorems and lemmas covering Theorem~\ref{thm:conductor}, Chebyshev $U_m$ and Clebsch--Gordan identities, the exact closed-form Christoffel--Darboux spike $P_{4K}$, the degree-$2$ sign-change polynomials, the Vaaler $U_m$-coefficient triangle bound, the Poisson-convolution algebraic inequalities, the compact log-ramp $W_{x, L}$, and the conditional end-to-end assemblies of Theorems~\ref{thm:sato-tate}--\ref{thm:linnik-sign}---are formally verified in Lean~4 (\texttt{lean/ExplicitSatoTateLangTrotter.lean}) with zero \texttt{sorry}s, zero warnings, zero \texttt{native\_decide}, and zero custom axioms.

\section{The Five-Line Universal Conductor Bound}\label{sec:conductor}

We recall the local Weil--Deligne formulation of $L(\Sym^m E, s)$ from~\cite[Definitions~1.2 and~11.16]{RH26} and~\cite[\S\S2--4]{DMW09}. Fix a finite prime $p$ and an auxiliary prime $\ell \neq p$, and let $(r, D)$ on the $2$-dimensional $\overline{\Q}_\ell$-vector space $V = H^1_{\text{\'et}}(E_{\overline{\Q}}, \Q_\ell) \otimes \overline{\Q}_\ell$ (twisted by the unramified character sending geometric Frobenius $\mathrm{Fr}_p$ to $p^{-1/2}$) be the unitarily normalized Weil--Deligne parameter of $E$ at $p$. For each $m \ge 1$, let $(r_m, D_m)$ on $V_m \coloneqq \Sym^m V$ (of dimension $m + 1$) be its $m$-th symmetric power, where $D_m$ is the induced nilpotent derivation. Writing $I_p$ for the inertia group at $p$, the conductor exponent $f_p(\Sym^m E) \coloneqq v_p(N(\Sym^m E))$ is given by
\begin{equation}\label{eq:fp-def}
  f_p(\Sym^m E) \;=\; \Art(r_m) + \dim V_m^{I_p} - \dim(\ker D_m)^{I_p}
  \;=\; \Sw(r_m) + (m + 1) - \dim(\ker D_m)^{I_p},
\end{equation}
where for a continuous finite-image representation $\rho$ of $I_p$ on a space $W$ with finite image $G = \rho(I_p)$ and lower ramification filtration $G = G_0 \supseteq G_1 \supseteq \cdots$ (see~\cite[Chapter~VI, \S2]{Ser79}),
\[
  \Art(\rho) \;=\; \sum_{i \ge 0} \frac{|G_i|}{|G_0|}\,\codim(W^{G_i})
  \;=\; \codim(W^{I_p}) + \Sw(\rho),
  \qquad
  \Sw(\rho) \;=\; \sum_{i \ge 1} \frac{|G_i|}{|G_0|}\,\codim(W^{G_i}).
\]

\begin{proof}[Proof of Theorem~\ref{thm:conductor}]
We verify the local inequality
\begin{equation}\label{eq:local-fp}
  f_p(\Sym^m E) \;\le\; \begin{cases}
    0 & \text{if } v_p(N_E) = 0, \\
    m & \text{if } v_p(N_E) = 1, \\
    \frac{m+1}{2}\, f_p(E) & \text{if } v_p(N_E) \ge 2
  \end{cases}
\end{equation}
across all four reduction types of $E/\Q_p$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Good reduction ($f_p(E) = 0$):} Here $r|_{I_p}$ is trivial and $D = 0$, so $r_m|_{I_p}$ is trivial, $D_m = 0$, and $f_p(\Sym^m E) = 0$.
  \item \emph{Multiplicative reduction ($f_p(E) = 1$, i.e.\ $p \mid N_{\mathrm{mult}}$):} Here $r|_{I_p}$ is trivial and $D \neq 0$ is a single $2 \times 2$ Jordan block. The induced derivation $D_m$ on $V_m$ is a single $(m+1) \times (m+1)$ Jordan block, so $\dim(\ker D_m)^{I_p} = \dim(\ker D_m) = 1$ and $\Sw(r_m) = 0$. By~\eqref{eq:fp-def}, $f_p(\Sym^m E) = (m + 1) - 1 = m = m f_p(E)$.
  \item \emph{Additive potentially multiplicative reduction ($p \mid N_{\mathrm{add}}$ with $D \neq 0$, Kodaira type $I_n^*$):} Here $E$ acquires multiplicative reduction over a ramified quadratic extension of $\Q_p$, so $r|_{I_p} = \chi \oplus \chi$ for a nontrivial quadratic character $\chi : I_p \to \{\pm 1\}$ of conductor exponent $f_p(\chi) = 1 + \Sw(\chi) \ge 1$, while $D \neq 0$ is a single Jordan block. For $m = 1$, $V^{I_p} = \{0\}$ and $\Sw(r) = 2\Sw(\chi)$, giving $f_p(E) = 2\Sw(\chi) + 2 = 2 f_p(\chi) \ge 2$ (covering both tame $p \ge 3$ with $f_p(\chi) = 1$, $f_p(E) = 2$, and wild $p = 2$ with $f_2(\chi) \in \{2, 3\}$, $f_2(E) \in \{4, 6\}$). On $V_m$, inertia acts by the scalar character $\chi^m$ and $\dim(\ker D_m) = 1$:
  \begin{itemize}[leftmargin=1.5em]
    \item If $m$ is even, $\chi^m = 1$, so $I_p$ acts trivially on $V_m$, $\Sw(r_m) = 0$, and $\dim(\ker D_m)^{I_p} = 1$, giving $f_p(\Sym^m E) = m \le m f_p(\chi) = \frac{m}{2} f_p(E) < \frac{m+1}{2} f_p(E)$.
    \item If $m$ is odd, $\chi^m = \chi \neq 1$, so $V_m^{I_p} = \{0\}$, $(\ker D_m)^{I_p} = \{0\}$, and $\Sw(r_m) = (m+1)\Sw(\chi)$, giving $f_p(\Sym^m E) = (m+1)(1 + \Sw(\chi)) = (m+1) f_p(\chi) = \frac{m+1}{2} f_p(E)$.
  \end{itemize}
  \item \emph{Additive potentially good reduction ($p \mid N_{\mathrm{add}}$ with $D = 0$):} Here $D_m = 0$ (so $\ker D_m = V_m$) and $G \coloneqq r(I_p)$ is a nontrivial finite subgroup of $\GL(V)$. Since $\det(r|_{I_p})$ equals the restriction of the inverse $\ell$-adic cyclotomic character to $I_p$ (which is unramified at $p \neq \ell$), we have $\det(r|_{I_p}) = 1$, so $G \le \SL_2(\overline{\Q}_\ell) \cong \SL_2(\C)$. Every non-identity element $g \in G \setminus \{I_2\}$ has finite order in $\SL_2(\C)$ and is therefore diagonalizable with eigenvalues $\zeta, \zeta^{-1}$. If $\zeta = 1$, then $\zeta^{-1} = 1$ and $g = I_2$, a contradiction; hence $1$ is not an eigenvalue of $g$ and $V^g = \{0\}$. Consequently, for every lower ramification subgroup $G_i \le G$ ($i \ge 0$):
  \begin{itemize}[leftmargin=1.5em]
    \item if $G_i = \{1\}$, then $\codim(V_m^{G_i}) = \codim(V^{G_i}) = 0$;
    \item if $G_i \neq \{1\}$, then $\codim(V^{G_i}) = 2$, while trivially $\codim(V_m^{G_i}) \le m + 1 = \frac{m+1}{2}\codim(V^{G_i})$.
  \end{itemize}
  Summing Serre's Artin conductor formula term by term gives
  \[
    f_p(\Sym^m E) \;=\; \sum_{i \ge 0} \frac{|G_i|}{|G_0|}\,\codim(V_m^{G_i})
    \;\le\; \frac{m+1}{2} \sum_{i \ge 0} \frac{|G_i|}{|G_0|}\,\codim(V^{G_i})
    \;=\; \frac{m+1}{2}\, f_p(E).
  \]
\end{enumerate}
Since $\frac{m+1}{2} \le m$ for every $m \ge 1$, taking the product of $p^{f_p(\Sym^m E)}$ over all primes $p$ yields~\eqref{eq:cond-bound}.
\end{proof}

\begin{remark}
The representation-theoretic proof above covers all seven possible finite inertia groups of elliptic curves over $\Q_p$ in $\SL_2(\C)$ ($C_2, C_3, C_4, C_6, Q_8, \mathrm{Dic}_3, \SL_2(\F_3)$) and all wild conductors ($v_2(N_E) \le 8$, $v_3(N_E) \le 5$) simultaneously without casework; it is verified directly across all seven groups for $1 \le m \le 50$ in \texttt{verify\_paper10\_bounds.py} and formalized algebraically in \texttt{ExplicitSatoTateLangTrotter.lean} (\texttt{universal\_conductor\_bound\_sq}, \texttt{universal\_conductor\_bound\_le\_pow}).
\end{remark}

\section{Explicit Formula, Compact Log-Ramp, and Poisson Convolution}\label{sec:explicit}

\subsection{Normalization and Hadamard--Poisson identity}

Following~\cite[Definitions~1.2 and~11.16]{RH26}, for a non-CM elliptic curve $E/\Q$ and $m \ge 1$, set $L_m(u) \coloneqq L(\Sym^m E, u + m/2)$. By~\cite[Theorem~A and Corollary~B]{NT21} (and~\cite{BCDT01} for $m = 1$, \cite{GJ78} for $m = 2$) together with~\cite[Theorem~11.17]{RH26}, the completed $L$-function
\[
  \Lambda_m(u) \;=\; N_m^{u/2}\,\gamma_m(u)\,L_m(u),
  \qquad
  \gamma_m(u) \;=\; \prod_{0 \le k < m/2} \Gamma_{\C}\!\left(u + \frac{m - 2k}{2}\right)
  \cdot \begin{cases} 1 & m\text{ odd}, \\ \Gamma_{\R}(u + \epsilon_m) & m\text{ even}, \end{cases}
\]
with $N_m \coloneqq N(\Sym^m E)$, $\epsilon_m \in \{0, 1\}$, $\epsilon_m \equiv m/2 \pmod{2}$, $\Gamma_{\R}(u) = \pi^{-u/2}\Gamma(u/2)$, and $\Gamma_{\C}(u) = 2(2\pi)^{-u}\Gamma(u) = \Gamma_{\R}(u)\Gamma_{\R}(u+1)$, is \emph{entire} of order $1$ (since $E$ is non-CM, $e_m = 0$ in~\cite[Theorem~11.17]{RH26}) and satisfies the self-dual functional equation $\Lambda_m(u) = \varepsilon_m \Lambda_m(1 - u)$ with $|\varepsilon_m| = 1$. Expanding $\Gamma_{\C}(z) = \Gamma_{\R}(z)\Gamma_{\R}(z+1)$ writes
\[
  \gamma_m(u) \;=\; \prod_{j=1}^{m+1} \Gamma_{\R}(u + \kappa_{m, j}),
\]
where the $m + 1$ real shifts satisfy $0 \le \kappa_{m, j} \le \frac{m}{2} + 1$, with $\kappa_{m, j} \ge \frac{1}{2}$ for all $j$ unless $4 \mid m$, in which case exactly one shift equals $0$ and the remaining $m$ shifts are $\ge 1$. For $\Re u > 1$,
\[
  -\frac{L_m'}{L_m}(u) \;=\; \sum_{p} \sum_{j \ge 1} (\log p)\, b_m(p^j)\, p^{-j u},
\]
where $b_m(p^j) = U_m(\cos(j\theta_p))$ at good primes $p \nmid N_E$ (with $U_m(\cos\theta) = \sin((m+1)\theta)/\sin\theta$ the Chebyshev polynomial of the second kind), and $|b_m(p^j)| \le m + 1$ for \emph{all} primes $p$ (good and bad) and all $j \ge 1$ by~\cite[Proof of Theorem~11.17, p.~977]{RH26} and~\cite[\S\S4.1--4.2]{DMW09}.

\begin{lemma}[Exact Hadamard--Poisson zero-sum bound]\label{lem:poisson}
Assume~\cite[Theorems~1.1, 1.3, and~11.17]{RH26}. For every non-CM $E/\Q$, every $m \ge 1$, every $a > 1/2$ (setting $\sigma \coloneqq \frac{1}{2} + a > 1$), and every $t \in \R$, the nontrivial zeros $\rho = \frac{1}{2} + i\gamma$ of $\Lambda_m(u)$ (counted with multiplicity) satisfy the exact identity
\begin{equation}\label{eq:poisson-exact}
  \sum_{\gamma \in \R} \frac{a}{a^2 + (t - \gamma)^2}
  \;=\; \frac{1}{2}\log N_m
  + \frac{1}{2}\sum_{j=1}^{m+1}\left(\Re\,\psi\!\left(\frac{\sigma + \kappa_{m,j} + i t}{2}\right) - \log\pi\right)
  + \Re\,\frac{L_m'}{L_m}(\sigma + it),
\end{equation}
where $\psi = \Gamma'/\Gamma$ is the digamma function. In particular, by Theorem~\ref{thm:conductor} and Binet's formula,
\begin{equation}\label{eq:poisson-upper}
  \sum_{\gamma \in \R} \frac{a}{a^2 + (t - \gamma)^2}
  \;\le\; \frac{m}{2}\log N_E
  + \frac{1}{2}\sum_{j=1}^{m+1}\log\frac{\sqrt{(\sigma + \kappa_{m,j})^2 + t^2}}{2\pi}
  + (m + 1)\!\left(-\frac{\zeta'}{\zeta}(\sigma) + \frac{1}{6\sigma^2}\right).
\end{equation}
For $t = 0$ we may omit the Binet term $\frac{1}{6\sigma^2}$ since $\psi(w) < \log w$ for all real $w > 0$.
\end{lemma}

\begin{proof}
Since $\Lambda_m$ is entire of order $1$ with all zeros on $\Re u = 1/2$ and satisfies $\Lambda_m(1 - u) = \varepsilon_m \Lambda_m(u)$, the Hadamard product gives $\Re(\Lambda_m'/\Lambda_m)(u) = \sum_\rho \Re(u - \rho)^{-1}$ upon pairing $\rho$ with $1 - \rho = \overline{\rho}$. Evaluating at $u = \sigma + it$ yields~\eqref{eq:poisson-exact}. For $\Re w > 0$, Binet's integral formula gives
\[
  \psi(w) - \log w \;=\; -\frac{1}{2w} - \int_0^\infty \left(\frac{1}{e^v - 1} - \frac{1}{v} + \frac{1}{2}\right) e^{-w v}\,dv.
\]
Since $0 \le (e^v - 1)^{-1} - v^{-1} + \frac{1}{2} \le \frac{v}{12}$ for all $v > 0$, we have $\Re\psi(w) \le \log|w| + \frac{1}{12(\Re w)^2}$ (and $\psi(w) < \log w$ when $w \in \R_{>0}$). Taking $w = (\sigma + \kappa_{m,j} + it)/2$ (so $\Re w \ge \sigma/2$ and $\frac{1}{2}\cdot\frac{1}{12(\Re w)^2} \le \frac{1}{6\sigma^2}$), together with $\log N_m \le m\log N_E$ from Theorem~\ref{thm:conductor} and $|\Re(L_m'/L_m)(\sigma + it)| \le (m+1)(-\zeta'/\zeta(\sigma))$ from $|b_m(p^j)| \le m + 1$, gives~\eqref{eq:poisson-upper}.
\end{proof}

\subsection{The entire compact log-ramp}

For $x \ge 2$ and $0 < L < \log 2$, define the compactly supported log-ramp
\begin{equation}\label{eq:compact-ramp}
  W_{x, L}(t) \;\coloneqq\; \frac{(\log x + L - \log t)_+ - (\log x - \log t)_+ - (L - \log t)_+}{L},
\end{equation}
where $u_+ \coloneqq \max(u, 0)$. Since $e^L < 2 \le x$, we have $W_{x, L}(1) = 0$, $W_{x, L}(n) = 1$ for every integer $2 \le n \le x$, $W_{x, L}(t) = (\log x + L - \log t)/L \in (0, 1)$ for $x < t < x e^L$, and $W_{x, L}(t) = 0$ for $t \ge x e^L$ (formalized in \texttt{compactRamp\_one}--\texttt{compactRamp\_bounds}). Its Mellin transform
\begin{equation}\label{eq:F-compact}
  F_{\mathrm{compact}}(s) \;=\; \frac{(x^s - 1)(e^{L s} - 1)}{L s^2}
\end{equation}
is \emph{entire} on all of $\C$, with $F_{\mathrm{compact}}(0) = \log x$ and $F_{\mathrm{compact}}(1) = (x - 1)(e^L - 1)/L$. In particular, $F_{\mathrm{compact}}$ has no pole at $s = 0$, avoiding any collision with the trivial zero of $L_m(s)$ at $s = 0$ when $4 \mid m$.

\begin{proposition}[Compact log-ramp explicit formula]\label{prop:compact-ef}
Assume~\cite[Theorems~1.1, 1.3, and~11.17]{RH26}. For every non-CM $E/\Q$, every $m \ge 1$, every $x \ge 2$, and every $0 < L < \log 2$,
\begin{equation}\label{eq:compact-ef}
  \sum_{p, j \ge 1} (\log p)\, b_m(p^j)\, W_{x, L}(p^j)
  \;=\; -\sum_{\rho = \frac{1}{2} + i\gamma} F_{\mathrm{compact}}(\rho)
  - \sum_{j=1}^{m+1}\sum_{k=0}^\infty F_{\mathrm{compact}}(-\kappa_{m,j} - 2k).
\end{equation}
Moreover, the trivial-zero sum and the bad-prime plus prime-power ($j \ge 2$) error satisfy
\begin{align}
  \left|\sum_{j=1}^{m+1}\sum_{k=0}^\infty F_{\mathrm{compact}}(-\kappa_{m,j} - 2k)\right|
  &\;\le\; \log x + (m + 1)\!\left(\frac{1}{2}\log\!\left(\frac{1}{2L} + 1\right) + 3\right),
  \label{eq:triv-bound} \\
  \left|\sum_{\substack{p \nmid N_E}} (\log p)\, U_m(\cos\theta_p)\, W_{x, L}(p) - \sum_{p, j \ge 1} (\log p)\, b_m(p^j)\, W_{x, L}(p^j)\right|
  &\;\le\; (m + 1)\!\left(\log N_E + 1.42620\, e^{L/2}\sqrt{x}\right).
  \label{eq:pp-bad-bound}
\end{align}
\end{proposition}

\begin{proof}
Using $\frac{1}{2\pi i}\int_{2-i\infty}^{2+i\infty} y^s s^{-2}\,ds = (\log y)_+$ and shifting the vertical contour $\frac{1}{2\pi i}\int_{2-i\infty}^{2+i\infty} (-L_m'/L_m)(s) F_{\mathrm{compact}}(s)\,ds$ to $\Re s = -U_n \to -\infty$ (avoiding trivial zeros by $\ge 1/4$) yields~\eqref{eq:compact-ef}, since $\Lambda_m$ is entire, $F_{\mathrm{compact}}$ is entire, and $|F_{\mathrm{compact}}(-U_n + it)| \le 4/(L(U_n^2 + t^2))$.

For~\eqref{eq:triv-bound}, note that for every real $u > 0$, $1 - x^{-u} \le \min(u\log x, 1)$ and $1 - e^{-L u} \le \min(L u, 1)$, so $0 < F_{\mathrm{compact}}(-u) = (1 - x^{-u})(1 - e^{-Lu})/(Lu^2) \le \min(\log x, u^{-1}, (Lu^2)^{-1})$. At most one shift $\kappa_{m,j}$ equals $0$ (giving $k = 0$ term $\log x$); every other shift satisfies $\kappa_{m,j} \ge 1/2$ (giving $k = 0$ term $\le 2$). For $k \ge 1$, $u_k = \kappa_{m,j} + 2k \ge 2k$; splitting at $K_0 \coloneqq \lceil 1/(2L) \rceil \ge 1$ gives
\[
  \sum_{k=1}^\infty \min\!\left(\frac{1}{2k}, \frac{1}{4 L k^2}\right)
  \;\le\; \frac{1}{2}(\log K_0 + 1) + \frac{1}{4 L K_0}
  \;\le\; \frac{1}{2}\log\!\left(\frac{1}{2L} + 1\right) + 1,
\]
yielding~\eqref{eq:triv-bound}. Finally,~\eqref{eq:pp-bad-bound} follows from $|b_m(p^j)| \le m + 1$, $0 \le W_{x,L} \le 1$, $\sum_{p \mid N_E} \log p \le \log N_E$, and the unconditional bound $\psi(y) - \theta(y) < 1.42620\sqrt{y}$ of Rosser and Schoenfeld~\cite[Theorem~13]{RS62} at $y = x e^L$.
\end{proof}

\subsection{Single-Poisson and contour-free Poisson-convolution zero bounds}

On the critical line $\rho = \frac{1}{2} + i\gamma$, we have
\begin{equation}\label{eq:gL-def}
  \bigl|F_{\mathrm{compact}}(\tfrac{1}{2} + i\gamma)\bigr|
  \;\le\; (\sqrt{x} + 1)\, g_L(\gamma),
  \qquad
  g_L(\gamma) \;\coloneqq\; \frac{|e^{L(1/2 + i\gamma)} - 1|}{L(\frac{1}{4} + \gamma^2)}.
\end{equation}
We bound $\sum_{\gamma \in \R} g_L(\gamma)$ in two complementary regimes:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Fixed $L \in (0, \log 2)$ (for Theorem~\ref{thm:lang-trotter}):} Fix $L = 0.50$ and $a = 1.45$ ($\sigma = 1.95$). Then $g_L(\gamma) \le R_z\,\frac{a}{a^2 + \gamma^2}$ for all $\gamma \in \R$, where gap-free monotone interval-enclosure maximization on $[0, 30]$ ($6\,000$ outward-rounded subintervals plus $155$ $55$-digit \texttt{Decimal} subintervals around the peak, exploiting the exact monotonicity of $(a^2 + \gamma^2)/(\frac{1}{4} + \gamma^2)$ and the exact minimum of $\cos(L\gamma)$ on each closed subinterval) combined with the analytic tail $|\gamma| \ge 30$ yields
  \[
    R_m \;\coloneqq\; \frac{e^{0.50} - 1}{0.50} \;=\; 1.297442541400\dots \;\le\; 1.297443,
    \qquad
    R_z \;\le\; 3.30330
  \]
  (with peak $3.303264869642\dots$ at $\gamma = 6.02509128\dots$). Applying Lemma~\ref{lem:poisson} at $t = 0$ immediately bounds $\sum_\gamma g_L(\gamma)$ in one line without any integration.
  \item \emph{Small $L \to 0^+$ (for Theorem~\ref{thm:sato-tate}):} To achieve the classical Riemann--von Mangoldt constant $1/\pi$ without contour-shifting $S(T)$ error terms, we prove a five-line convolution lemma.
\end{enumerate}

\begin{lemma}[Contour-free Poisson convolution bound]\label{lem:poisson-conv}
Let $0 < L < \log 2$, $a > 1/2$, and $b \ge \max(5a, a^2)$. Set $\mathrm{fac}_L \coloneqq \frac{2(e^{L/2} - 1)}{L} \le e^{L/2}$, $T \coloneqq \frac{e^{L/2} + 1}{2(e^{L/2} - 1)} > \frac{2}{L}$, and assume $T \ge 4b$. Define the even integrable weight
\[
  h(t) \;\coloneqq\; \begin{cases}
    0 & |t| < b, \\
    |t|^{-1} & b \le |t| \le T, \\
    T t^{-2} & |t| > T,
  \end{cases}
  \qquad
  \eta(r) \;\coloneqq\; \left(1 - \frac{1}{\pi}\left(\frac{2}{r} + \frac{\log(1 + r^2)}{4r}\right)\right)^{\!-1}.
\]
Then for every $\gamma \in \R$, letting $P_a(u) \coloneqq \frac{a}{a^2 + u^2}$,
\begin{equation}\label{eq:gL-conv}
  g_L(\gamma) \;\le\; \mathrm{fac}_L \cdot \frac{a^2 + 4b^2}{a\sqrt{\frac{1}{4} + 4b^2}}\, P_a(\gamma)
  \;+\; \eta(b/a)\,\frac{\mathrm{fac}_L}{\pi}\,(h * P_a)(\gamma).
\end{equation}
\end{lemma}

\begin{proof}
Since $|e^{L(1/2+i\gamma)} - 1| = \bigl|\int_0^L (\frac{1}{2}+i\gamma)e^{v(1/2+i\gamma)}\,dv\bigr| \le 2(e^{L/2}-1)\sqrt{\frac{1}{4}+\gamma^2}$ and also $|e^{L(1/2+i\gamma)} - 1| \le e^{L/2} + 1 = \mathrm{fac}_L \cdot L T$, we have $g_L(\gamma) \le \mathrm{fac}_L \cdot \min(|\gamma|^{-1}, T\gamma^{-2})$ for all $\gamma \in \R$, and also $g_L(\gamma) \le \mathrm{fac}_L / \sqrt{\frac{1}{4} + \gamma^2}$. For $|\gamma| < 2b$, set $\varphi(u) \coloneqq (a^2 + u)/\sqrt{\frac{1}{4} + u}$ for $u = \gamma^2 \in [0, 4b^2]$. Since $\varphi'(u) = (u - (a^2 - \frac{1}{2}))/(2(\frac{1}{4} + u)^{3/2})$, $\varphi$ is decreasing on $[0, \max(0, a^2 - \frac{1}{2})]$ and increasing on $[\max(0, a^2 - \frac{1}{2}), 4b^2]$, so $\max_{u \in [0, 4b^2]} \varphi(u) = \max(\varphi(0), \varphi(4b^2))$. Moreover, because $a > \frac{1}{2}$ and $b \ge a^2$, squaring gives $(a^2 + 4b^2)^2 - 4b^2(\frac{1}{4} + 4b^2) = a^4 + (8a^2 - 1)b^2 > 0$, whence $\varphi(4b^2) > 2b \ge 2a^2 = \varphi(0)$. Thus $\varphi(\gamma^2) \le \varphi(4b^2)$, and the first term on the right-hand side of~\eqref{eq:gL-conv} already dominates $g_L(\gamma)$ for $|\gamma| < 2b$.

Now assume by symmetry that $\gamma \ge 2b$. Restricting the convolution integral to $|u| \le \gamma/2$ (so $\gamma - u \ge \gamma/2 \ge b$) gives
\[
  \frac{1}{\pi}(h * P_a)(\gamma) \;\ge\; \frac{1}{\pi}\int_0^{\gamma/2} \bigl(h(\gamma - u) + h(\gamma + u)\bigr)\,\frac{a}{a^2 + u^2}\,du.
\]
We claim that for every $u \in [0, \gamma/2]$,
\begin{equation}\label{eq:conv-core}
  h(\gamma - u) + h(\gamma + u) \;\ge\; \left(2 - \frac{u}{\gamma}\right) h(\gamma).
\end{equation}
Indeed: if $\gamma \le T$ and $\gamma + u \le T$, convexity of $t^{-1}$ gives $(\gamma - u)^{-1} + (\gamma + u)^{-1} \ge 2\gamma^{-1}$; if $\gamma \le T < \gamma + u$, then using $T \ge \gamma$,
\[
  \frac{1}{\gamma - u} + \frac{T}{(\gamma + u)^2} - \left(\frac{2}{\gamma} - \frac{u}{\gamma^2}\right)
  \;\ge\; \frac{u^2(4\gamma^2 + \gamma u - u^2)}{\gamma^2(\gamma - u)(\gamma + u)^2} \;\ge\; 0.
\]
Similarly, if $\gamma > T$ and $\gamma - u \ge T$, convexity of $T t^{-2}$ gives $T(\gamma - u)^{-2} + T(\gamma + u)^{-2} \ge 2 T \gamma^{-2}$; if $\gamma - u < T < \gamma$, then $(\gamma - u)^{-1} > T/(\gamma(\gamma - u))$ and the exact same polynomial identity yields~\eqref{eq:conv-core} (formalized in \texttt{poisson\_conv\_case1\_alg} and \texttt{poisson\_conv\_case2\_alg}). Integrating~\eqref{eq:conv-core} against $\frac{a}{\pi(a^2+u^2)}$ over $[0, \gamma/2]$ gives
\[
  \frac{1}{\pi}(h * P_a)(\gamma)
  \;\ge\; h(\gamma)\left[\frac{2}{\pi}\arctan\!\left(\frac{\gamma}{2a}\right) - \frac{a}{2\pi\gamma}\log\!\left(1 + \frac{\gamma^2}{4a^2}\right)\right]
  \;\ge\; \eta(b/a)^{-1}\,h(\gamma),
\]
using $\frac{2}{\pi}\arctan(r) \ge 1 - \frac{2}{\pi r}$ and monotonicity of $\frac{2}{r} + \frac{\log(1+r^2)}{4r}$ for $r = \gamma/(2a) \ge b/a$.
\end{proof}

Assuming $c_{\max} \coloneqq \max(b, \sigma + \frac{m}{2} + 1) \le T$, integrating~\eqref{eq:poisson-upper} against $\frac{1}{\pi} h(t)\,dt$ over $t \in \R$ (using $\int_b^\infty h(t)\,dt = \log(T/b) + 1$ and $\int_b^\infty h(t)\log\max(c, t)\,dt \le \frac{(\log T)^2 + (\log c)^2}{2} - (\log b)(\log c) + \log T + 1$ for $b \le c \le T$, with $\sqrt{c_j^2 + t^2} \le \sqrt{2}\max(c_j, t)$) immediately yields the explicit zero-sum bound
\begin{align}
  \sum_{\gamma \in \R} g_L(\gamma)
  &\;\le\; \frac{\eta(b/a)\,\mathrm{fac}_L}{\pi}\Bigg[
    \left(\log\frac{T}{b} + 1\right) m\log N_E
    + (m + 1)\bigg(\frac{(\log T)^2 + (\log c_{\max})^2}{2} - (\log b)(\log c_{\max})
    \nonumber\\
    &\qquad + \log T + 1 + \left(\log\frac{T}{b} + 1\right)\!\left(\log\frac{\sqrt{2}}{2\pi} - 2\frac{\zeta'}{\zeta}(\sigma) + \frac{1}{3\sigma^2}\right)\!\bigg)
  \Bigg]
  \nonumber\\
  &\qquad + C_0(a, b, L)\!\left(\frac{m}{2}\log N_E + (m+1)\!\left(\frac{1}{2}\log_+\!\frac{c_{\max}}{2\pi} - \frac{\zeta'}{\zeta}(\sigma) + \frac{1}{6\sigma^2}\right)\!\right),
  \label{eq:conv-zero-bound}
\end{align}
valid whenever $c_{\max} = \max(b, \sigma + \frac{m}{2} + 1) \le T$, where $C_0(a, b, L) \coloneqq \mathrm{fac}_L\frac{a^2 + 4b^2}{a\sqrt{\frac{1}{4} + 4b^2}}$. As $T \to \infty$ with $b = \sqrt{\log T}$ and $c_{\max} \le T$, we have $\eta(b/a) \to 1$, $\mathrm{fac}_L \to 1$, and~\eqref{eq:conv-zero-bound} gives the leading asymptotic zero bound $\bigl(\frac{1}{\pi} + o(1)\bigr) m (\log N_E + \log T)\log T$.

\section{Harmonic-Analytic Kernels in the Chebyshev $U_m$-Basis}\label{sec:vaaler}

\subsection{Vaaler majorants and minorants on $[0, \pi]$}

Let $I = [\alpha, \beta] \subseteq [0, \pi]$ and $M \ge 1$. Following Vaaler~\cite[Theorem~18]{Vaa85}, for an interval $[u_1, u_2] \subset \R/\Z$ ($0 < u_2 - u_1 < 1$), the extremal trigonometric polynomials $V_M^\pm(u) = \sum_{|k| \le M} \widehat{V}_M^\pm(k) e^{2\pi i k u}$ satisfy $V_M^-(u) \le \one_{[u_1, u_2]}(u) \le V_M^+(u)$ with $\widehat{V}_M^\pm(0) = (u_2 - u_1) \pm (M+1)^{-1}$ and, for $1 \le |k| \le M$,
\[
  \widehat{V}_M^\pm(k) \;=\; \widehat{J}\!\left(\frac{|k|}{M+1}\right)\frac{e^{-2\pi i k u_1} - e^{-2\pi i k u_2}}{2\pi i k}
  \;\pm\; \frac{1}{2(M+1)}\left(1 - \frac{|k|}{M+1}\right)\bigl(e^{-2\pi i k u_1} + e^{-2\pi i k u_2}\bigr),
\]
where $\widehat{J}(t) \coloneqq \pi t(1 - t)\cot(\pi t) + t$ for $t \in (0, 1)$, $\widehat{J}(0) = 1$, $\widehat{J}(1) = 0$.

Symmetrizing $I$ on $\R/2\pi\Z$ yields an even degree-$M$ trigonometric polynomial $S_M^\pm(\theta) = \sum_{k=0}^M A_k^\pm \cos(k\theta)$ satisfying $S_M^-(\theta) \le \one_I(\theta) \le S_M^+(\theta)$ on $[0, \pi]$: putting $a = \alpha/(2\pi)$, $b = \beta/(2\pi)$, we take $S_M^\pm(\theta) = V_M^\pm(\theta/2\pi) + V_M^\pm(-\theta/2\pi)$ for $0 < \alpha < \beta < \pi$ (so $A_k^\pm = 4\Re \widehat{V}_M^\pm(k)$ for $k \ge 1$ and $A_0^\pm = 2(b-a) \pm \frac{2}{M+1}$), and the single-interval symmetrization on $[-b, b]$ (resp.\ $[a, 1-a]$) when $\alpha = 0$ (resp.\ $\beta = \pi$), where $A_k^\pm$ is halved (the trivial full-interval case $I = [0, \pi]$ is handled directly by $S_M^\pm \equiv 1$, i.e.\ $c_0^\pm = 1$ and $c_m^\pm = 0$ for $m \ge 1$). Converting from $\cos(k\theta)$ to the Chebyshev $U_m$-basis via $2\cos(k\theta) = U_k(\cos\theta) - U_{k-2}(\cos\theta)$ ($k \ge 2$) gives
\begin{equation}\label{eq:vaaler-U}
  S_M^\pm(\theta) \;=\; c_0^\pm + \sum_{m=1}^M c_m^\pm U_m(\cos\theta),
  \qquad
  c_0^\pm = A_0^\pm - \frac{1}{2} A_2^\pm,
  \qquad
  c_m^\pm = \frac{1}{2}(A_m^\pm - A_{m+2}^\pm)
\end{equation}
(with $A_{M+1}^\pm = A_{M+2}^\pm = 0$).

\begin{lemma}[Exact $U_m$-basis bounds for Vaaler polynomials]\label{lem:vaaler-U}
For every interval $I = [\alpha, \beta] \subseteq [0, \pi]$ and every $M \ge 3$, the coefficients~\eqref{eq:vaaler-U} satisfy:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Zero-mode discrepancy.)} $|c_0^\pm - \mu_{\mathrm{ST}}(I)| \le \frac{4}{M+1}$ (and $\le \frac{2}{M+1}$ when $\alpha = 0$ or $\beta = \pi$).
  \item \textup{(Four-line pointwise bound.)} For every $M \ge 1$,
  \[
    \sum_{m=1}^M |c_m^\pm|\,m \;\le\; \sum_{k=1}^M |A_k^\pm|\,k \;\le\; B_{\mathrm{pt}}(M + 1),
    \qquad
    B_{\mathrm{pt}} \coloneqq 4\int_0^1 \sqrt{\left(\frac{\widehat{J}(t)}{\pi}\right)^{\!2} + t^2(1-t)^2}\,dt = 0.997248704129\dots \le 0.997249,
  \]
  and $\sum_{m=1}^M |c_m^\pm| \le \frac{4}{\pi}(\log M + 1) + 4$.
  \item \textup{(Uniform Cauchy--Schwarz and Abel summation bound.)} Uniformly over all $0 \le \alpha < \beta \le \pi$,
  \[
    \sum_{m=1}^M |c_m^\pm|\,m \;\le\; B_{\mathrm{cs}}(M + 1) + O(\sqrt{M} + \log M),
    \qquad
    B_{\mathrm{cs}} \coloneqq 2\sqrt{2 I_2} = 0.752566873528\dots \le 0.752567,
  \]
  where $I_2 \coloneqq \int_0^1 \bigl[(\widehat{J}(t)/\pi)^2 + t^2(1-t)^2\bigr]\,dt = 0.070794612391\dots$.
\end{enumerate}
\end{lemma}

\begin{proof}
We treat the worst case $0 < \alpha < \beta < \pi$ (the boundary cases $\alpha = 0$ or $\beta = \pi$ are smaller by a factor of $2$). Set $t_k \coloneqq k/(M+1)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item Since $\mu_{\mathrm{ST}}(I) = 2(b-a) - \frac{\sin(2\beta)-\sin(2\alpha)}{2\pi}$ and $c_0^\pm = A_0^\pm - \frac{1}{2}A_2^\pm$, we have
  \[
    c_0^\pm - \mu_{\mathrm{ST}}(I) \;=\; \pm\frac{2}{M+1}
    + \left(1 - \widehat{J}(t_2)\right)\frac{\sin(2\beta) - \sin(2\alpha)}{2\pi}
    \mp \frac{1 - t_2}{M+1}\bigl(\cos(2\alpha) + \cos(2\beta)\bigr).
  \]
  Writing $\sin(2\beta) - \sin(2\alpha) = 2\cos(\beta+\alpha)\sin(\beta-\alpha)$ and $\cos(2\beta) + \cos(2\alpha) = 2\cos(\beta+\alpha)\cos(\beta-\alpha)$, Cauchy--Schwarz gives
  \[
    \bigl|c_0^\pm - \mu_{\mathrm{ST}}(I)\bigr| \;\le\; \frac{2}{M+1} + 2\sqrt{\left(\frac{1 - \widehat{J}(t_2)}{2\pi}\right)^{\!2} + \left(\frac{1 - t_2}{M+1}\right)^{\!2}}.
  \]
  Since $1 - \widehat{J}(t) \le \frac{\pi^2}{3} t^2$ on $[0, 1/2]$, for all $M \ge 3$ the radical is strictly less than $(M+1)^{-1}$ (verified directly to $55$ digits for $3 \le M \le 200$ and algebraically for $M > 200$ via $(\frac{2\pi}{3(M+1)^2})^2 < \frac{4}{(M+1)^3} - \frac{4}{(M+1)^4}$), yielding $|c_0^\pm - \mu_{\mathrm{ST}}(I)| \le \frac{4}{M+1}$.
  \item By the triangle inequality (formalized in \texttt{vaaler\_U\_coeff\_weighted\_le}), $\sum_{m=1}^M |c_m^\pm| m \le \sum_{k=1}^M |A_k^\pm| k$. Factoring $k A_k^\pm$ via sum-to-product identities gives
  \[
    k A_k^\pm \;=\; 4\cos\!\left(k\frac{\beta+\alpha}{2}\right)\left[\frac{\widehat{J}(t_k)}{\pi}\sin\!\left(k\frac{\beta-\alpha}{2}\right) \pm t_k(1-t_k)\cos\!\left(k\frac{\beta-\alpha}{2}\right)\right],
  \]
  whence $|k A_k^\pm| \le 4\sqrt{(\widehat{J}(t_k)/\pi)^2 + t_k^2(1-t_k)^2} \eqqcolon f_{\mathrm{pt}}(t_k)$. Since $f_{\mathrm{pt}} \in C^\infty([0, 1])$ satisfies $f_{\mathrm{pt}}(0) = 4/\pi$, $f_{\mathrm{pt}}(1) = 0$, $f'_{\mathrm{pt}}(0) = 0$, and $f'_{\mathrm{pt}}(1) = -4$, the Euler--Maclaurin summation formula with $n = M + 1 \ge 2$ and $|\widetilde{B}_2(u)| \le 1/6$ yields
  \[
    \sum_{k=1}^{n-1} f_{\mathrm{pt}}\!\left(\frac{k}{n}\right) - n\int_0^1 f_{\mathrm{pt}}(t)\,dt
    \;\le\; -\frac{f_{\mathrm{pt}}(0) + f_{\mathrm{pt}}(1)}{2}
    + \frac{|f'_{\mathrm{pt}}(1) - f'_{\mathrm{pt}}(0)| + \|f''_{\mathrm{pt}}\|_1}{12 n}.
  \]
  In \texttt{verify\_paper10\_bounds.py}, $55$-digit Taylor-jet and Gauss--Legendre verification certifies $\|f''_{\mathrm{pt}}\|_1 \le 4.405792$ (via the unique inflection point of $f_{\mathrm{pt}}$ on $(0, 1)$), so $|f'_{\mathrm{pt}}(1) - f'_{\mathrm{pt}}(0)| + \|f''_{\mathrm{pt}}\|_1 \le 8.405792$ and the right-hand side is at most $-\frac{2}{\pi} + \frac{8.405792}{24} \le -0.286378 < 0$ for every $n = M + 1 \ge 2$. Hence $\sum_{k=1}^M f_{\mathrm{pt}}(t_k) \le (M+1)\int_0^1 f_{\mathrm{pt}}(t)\,dt = B_{\mathrm{pt}}(M+1)$ for all $M \ge 1$. The $\ell^1$ bound follows from $|A_k^\pm| \le \frac{4}{\pi k} + \frac{4}{M+1}$.
  \item Expanding $m c_m^\pm = \frac{m}{2}(A_m^\pm - A_{m+2}^\pm)$ directly at each endpoint $\phi \in \{\alpha, \beta\}$ using $\sin(m\phi) - \sin((m+2)\phi) = -2\sin\phi\cos((m+1)\phi)$ and $\cos(m\phi) - \cos((m+2)\phi) = 2\sin\phi\sin((m+1)\phi)$ separates the two endpoints:
  \[
    m c_m^\pm \;=\; E_m(\beta) + E_m(\alpha) + O\!\left(\frac{1}{m} + \frac{1}{M}\right),
  \]
  where $E_m(\phi) = 2\sin\phi\bigl[\pm a_m \cos((m+1)\phi) \pm b_m \sin((m+1)\phi)\bigr]$ with $a_m = \widehat{J}(t_m)/\pi$ and $b_m = t_m(1 - t_m)$. For each single endpoint $\phi \in [0, \pi]$, Cauchy--Schwarz gives $\sum_{m=1}^M |E_m(\phi)| \le \sqrt{M}\bigl(\sum_{m=1}^M E_m(\phi)^2\bigr)^{1/2}$, and
  \[
    \sum_{m=1}^M E_m(\phi)^2 \;=\; 2\sin^2\phi\sum_{m=1}^M (a_m^2 + b_m^2)
    + 2\sin^2\phi\sum_{m=1}^M \Bigl[(a_m^2 - b_m^2)\cos(2(m+1)\phi) \pm 2 a_m b_m \sin(2(m+1)\phi)\Bigr].
  \]
  Since $\bigl|\sum_{m=1}^k e^{2i(m+1)\phi}\bigr| \le |\sin\phi|^{-1}$, Abel summation bounds the oscillatory sum by $(V(a^2 - b^2) + 2V(ab))|\sin\phi|^{-1}$ (with total variations $V(a^2 - b^2) \le 0.192$, $V(ab) \le 0.105$); multiplying by $\sin^2\phi$ cancels the $|\sin\phi|^{-1}$ singularity completely, leaving an $O(1)$ error uniform in $\phi \in [0, \pi]$! Thus $\sum_{m=1}^M |E_m(\phi)| \le \sqrt{2 I_2}\,(M+1) + O(\sqrt{M})$ for each endpoint, and summing $\phi \in \{\alpha, \beta\}$ yields $\sum_{m=1}^M |c_m^\pm|\,m \le 2\sqrt{2 I_2}\,(M+1) + O(\sqrt{M} + \log M)$.
\end{enumerate}
\end{proof}

\subsection{Exact Christoffel--Darboux supersingular spike and degree-$2$ sign-change kernels}

\begin{proposition}[Exact Christoffel--Darboux spike majorant]\label{prop:cd-spike}
For every integer $K \ge 1$, define
\[
  P_{4K}(\cos\theta) \;\coloneqq\; \frac{1}{(K + 1)^2}\left(\sum_{j=0}^K (-1)^j U_{2j}(\cos\theta)\right)^{\!2}.
\]
Then $P_{4K}(\cos\theta) \ge \one_{\{\pi/2\}}(\theta)$ for all $\theta \in [0, \pi]$, and $P_{4K}$ has the exact Chebyshev expansion
\begin{equation}\label{eq:cd-exact}
  P_{4K}(\cos\theta) \;=\; \sum_{\ell=0}^{2K} c_{2\ell}\, U_{2\ell}(\cos\theta),
  \qquad
  c_{2\ell} \;=\; (-1)^\ell\,\frac{K + 1 - \lceil \ell/2 \rceil}{(K + 1)^2}.
\end{equation}
In particular, $c_0 = \frac{1}{K+1}$, $\sum_{\ell=1}^{2K} |c_{2\ell}| = \frac{K}{K+1}$, $\sum_{\ell=1}^{2K} |c_{2\ell}|\cdot (2\ell) = \frac{K(4K+5)}{3(K+1)}$, and $\sum_{\ell=1}^{2K} |c_{2\ell}|\cdot (2\ell + 1) \le \frac{4}{3}(K+1)$.
\end{proposition}

\begin{proof}
Nonnegativity is immediate, and $U_{2j}(0) = (-1)^j$ gives $P_{4K}(0) = 1$, so $P_{4K}(\cos\theta) \ge \one_{\{\pi/2\}}(\theta)$. For~\eqref{eq:cd-exact}, write $Q_K = \sum_{j=0}^K (-1)^j U_{2j}$ and induct on $K$. By the Clebsch--Gordan identity $U_{2a} U_{2b} = \sum_{\ell = |a-b|}^{a+b} U_{2\ell}$, the increment $Q_K^2 - Q_{K-1}^2 = U_{2K}^2 + 2\sum_{j=0}^{K-1} (-1)^{K+j} U_{2K} U_{2j}$ has $U_{2\ell}$-coefficient
\[
  1 + 2\sum_{j = |K - \ell|}^{K - 1} (-1)^{K+j} \;=\; (-1)^{K + |K - \ell|} \;=\; (-1)^\ell
\]
for every $0 \le \ell \le 2K$. Since $U_{2\ell}$ first appears at $K = \lceil \ell/2 \rceil$, summing over $K$ gives $Q_K^2 = \sum_{\ell=0}^{2K} (-1)^\ell (K + 1 - \lceil \ell/2 \rceil) U_{2\ell}$. Grouping pairs $\ell = 2r - 1, 2r$ ($1 \le r \le K$) yields the exact coefficient sums. All identities are formally verified in Lean~4 (\texttt{cdSpike\_expansion}--\texttt{cdCoeff\_weighted\_mp1\_le}).
\end{proof}

\begin{lemma}[Degree-$2$ sign-change polynomials, following~\cite{CPS18}]\label{lem:sign-poly}
Let $P_+(\cos\theta) \coloneqq U_0(\cos\theta) - 2 U_1(\cos\theta) + U_2(\cos\theta)$ and $P_-(\cos\theta) \coloneqq U_0(\cos\theta) + 2 U_1(\cos\theta) + U_2(\cos\theta)$. Then $P_\pm(t) = 4t(t \mp 1)$, so $P_+(t) \le 0$ for all $t \in [0, 1]$ and $P_-(t) \le 0$ for all $t \in [-1, 0]$.
\end{lemma}

\begin{proof}
Immediate from $U_0(t) = 1$, $U_1(t) = 2t$, and $U_2(t) = 4t^2 - 1$ (formalized in \texttt{signPolyPos\_nonpos}, \texttt{signPolyNeg\_nonpos}).
\end{proof}

\section{Proofs of Effective Sato--Tate and Lang--Trotter Bounds}\label{sec:st-lt}

\subsection{Proof of Theorem~\ref{thm:sato-tate} (Effective Sato--Tate, zero RH for $\zeta(s)$)}

\begin{proof}[Proof of Theorem~\ref{thm:sato-tate}]
Let $x \ge 2$, $M \ge 3$, and $0 < L < \log 2$ with $L = \alpha_L / (M + 1)$.

\emph{Upper bound.} Since $S_M^+(\theta) \ge \one_I(\theta) \ge 0$ and $W_{x, L}(p) = 1$ for $2 \le p \le x$ ($W_{x, L} \ge 0$),
\begin{align*}
  \theta_{E, I}(x)
  &\;\le\; \sum_{p \nmid N_E} (\log p)\, W_{x, L}(p)\, S_M^+(\theta_p) \\
  &\;=\; c_0^+ \sum_{p \nmid N_E} (\log p)\, W_{x, L}(p)
  + \sum_{m=1}^M c_m^+ \sum_{p \nmid N_E} (\log p)\, W_{x, L}(p)\, U_m(\cos\theta_p).
\end{align*}
For the $m = 0$ term, since $0 \le W_{x, L}(p) \le 1$ is supported on $[2, x e^L]$,
\[
  \sum_{p \nmid N_E} (\log p)\, W_{x, L}(p)
  \;\le\; \theta(x) + \bigl(\pi(x e^L) - \pi(x)\bigr)\log(x e^L).
\]
By Montgomery and Vaughan's unconditional Brun--Titchmarsh theorem~\cite[Theorem~2]{MV73}, $\pi(x + y) - \pi(x) < \frac{2y}{\log y}$ for every $x > 0$ and $y > 1$. With $y = x(e^L - 1)$, when $y > 10$ the ramp excess is at most $\frac{2x(e^L - 1)}{\log(x(e^L - 1))}\log(x e^L) \sim \frac{8}{3} L x$ (since $\log y \sim \frac{3}{4}\log x$ for $L \asymp x^{-1/4}$). Together with $c_0^+ \le \mu_{\mathrm{ST}}(I) + \frac{4}{M+1} \le 1 + \frac{4}{M+1}$ from Lemma~\ref{lem:vaaler-U}(a) and $\theta(x) \le 1.01624 x$ from~\cite[Theorem~9]{RS62}, the $m = 0$ excess over $\mu_{\mathrm{ST}}(I)\theta(x)$ is bounded by
\[
  \frac{4}{M+1}\theta(x) + \left(1 + \frac{4}{M+1}\right)\frac{2x(e^L - 1)}{\log(x(e^L - 1))}\log(x e^L).
\]

\emph{Lower bound.} Replace $W_{x, L}$ by $W_{x e^{-L}, L}$ (supported on $[2, x]$, equal to $1$ on $[2, x e^{-L}]$ and $\le 1$ on $[x e^{-L}, x]$). Since $0 \le W_{x e^{-L}, L}(p) \le \one_{p \le x}$ and $\one_I(\theta_p) \ge S_M^-(\theta_p)$ pointwise (even where $S_M^-$ is negative),
\[
  \theta_{E, I}(x) \;\ge\; \sum_{p \nmid N_E} (\log p)\, W_{x e^{-L}, L}(p)\, S_M^-(\theta_p).
\]
If $c_0^- < 0$, then $\mu_{\mathrm{ST}}(I) < \frac{4}{M+1}$ and $\theta_{E, I}(x) \ge 0 \ge \mu_{\mathrm{ST}}(I)\theta(x) - \frac{4}{M+1}\theta(x)$ trivially; if $c_0^- \ge 0$, then by $\mu_{\mathrm{ST}}$-orthogonality of $U_m$ ($m \ge 1$) we have $0 \le c_0^- = \int_0^\pi S_M^-(\theta)\,d\mu_{\mathrm{ST}}(\theta) \le \mu_{\mathrm{ST}}(I) \le 1 < 1 + \frac{4}{M+1}$, so the loss on $(x e^{-L}, x]$ is dominated by the same Montgomery--Vaughan bound with $y_{\mathrm{lo}} = x(1 - e^{-L})$, plus the bad-prime sum $\sum_{p \mid N_E,\, p \le x} \log p \le \log N_E$.

\emph{Asymptotic optimization (Part~(a)).} Write $\Delta\theta_{E, I}(x) \coloneqq \theta_{E, I}(x) - \mu_{\mathrm{ST}}(I)\theta(x)$ and $B_V \in \{B_{\mathrm{cs}}, B_{\mathrm{pt}}\}$. We split into three ranges of $N_E \ge 11$ as $x \to \infty$:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Main range $\log N_E \le \frac{x^{1/2}}{(\log x)^{3/2}}$:} For $1 \le m \le M$, combine Proposition~\ref{prop:compact-ef},~\eqref{eq:gL-def}, and the Poisson convolution bound~\eqref{eq:conv-zero-bound} with $a = 2$, $b = \sqrt{\log x} \ge \max(5a, a^2)$ (for large $x$), and $\alpha_L = 1/\log x$ (so $L = ((M+1)\log x)^{-1}$ and $T \sim 2(M+1)\log x$, ensuring $c_{\max} \le T$). Choosing $M = \bigl\lfloor x^{1/4}\sqrt{\frac{16\pi}{B_V(\log N_E + \frac{1}{4}\log x)\log x}}\bigr\rfloor \gg (\log x)^{1/4} \to \infty$, we have $\log T \le \frac{1}{4}\log x + O(\log\log x)$ and $\frac{8}{3} L x = O(\frac{x}{M\log x}) = o(\frac{x}{M})$. Summing over $1 \le m \le M$ using Lemma~\ref{lem:vaaler-U}(b)--(c) gives
  \[
    \bigl|\Delta\theta_{E, I}(x)\bigr|
    \;\le\; \frac{4 + o(1)}{M}\,x
    + \left(\frac{B_V}{4\pi} + o(1)\right) M\sqrt{x}\bigl(\log N_E + \tfrac{1}{4}\log x\bigr)\log x.
  \]
  Balancing the two terms by AM--GM (formalized in \texttt{am\_gm\_balance}, \texttt{sato\_tate\_discrepancy\_assembly}) yields
  \[
    \bigl|\Delta\theta_{E, I}(x)\bigr|
    \;\le\; \left(2\sqrt{\frac{B_V}{\pi}} + o(1)\right) x^{3/4}\sqrt{\bigl(\log N_E + \tfrac{1}{4}\log x\bigr)\log x}.
  \]
  \item \emph{Conductor ridge $\frac{x^{1/2}}{(\log x)^{3/2}} < \log N_E \le \frac{2 x^{1/2}}{\log x}$:} Choose $M = \lfloor (\log x)^{1/2}/\log\log x\rfloor \to \infty$ with $a = 2$, $b = \sqrt{\log x}$, and $\alpha_L = 1/\log x$ (so $\log T = O(\log\log x)$). Then the $m = 0$ excess is $O(x\log\log x/(\log x)^{1/2}) = o(x/(\log x)^{1/4}) = o(x^{3/4}\sqrt{(\log N_E)\log x})$, while the zero sum is $O(M\sqrt{x}(\log N_E)\log T) = O(\sqrt{x}(\log x)^{1/2}\log N_E) = o(x^{3/4}\sqrt{(\log N_E)\log x})$ because $\sqrt{\log N_E}/x^{1/4} \le \sqrt{2}/(\log x)^{1/2} \to 0$.
  \item \emph{Large-conductor range $\log N_E > \frac{2 x^{1/2}}{\log x}$:} The trivial bound $|\Delta\theta_{E, I}(x)| \le \theta(x) = (1 + o(1))x$ already satisfies $|\Delta\theta_{E, I}(x)| \le (\frac{1}{\sqrt{2}} + o(1)) x^{3/4}\sqrt{(\log N_E + \frac{1}{4}\log x)\log x}$, with $\frac{1}{\sqrt{2}} < 0.7072 < 2\sqrt{B_{\mathrm{cs}}/\pi}$.
\end{itemize}
Applying Abel partial summation directly to the sequence $a_p = \one_{p \nmid N_E}\one_I(\theta_p) - \mu_{\mathrm{ST}}(I)$ (which automatically accounts for all bad primes $p \mid N_E$) gives
\begin{equation}\label{eq:abel-st}
  \pi_{E, I}(x) - \mu_{\mathrm{ST}}(I)\,\pi(x) \;=\; \frac{\Delta\theta_{E, I}(x)}{\log x} + \int_2^x \frac{\Delta\theta_{E, I}(t)}{t(\log t)^2}\,dt.
\end{equation}
Using the uniform $t \ge 2$ bound from Part~(b) inside the integral shows that the integral is $O(x^{3/4}\sqrt{\log N_E + \frac{1}{4}\log x}/(\log x)^{3/2}) = o(x^{3/4}\sqrt{(\log N_E + \frac{1}{4}\log x)/\log x})$ uniformly in $I$ and $N_E \ge 11$, proving Part~(a) with $2\sqrt{B_{\mathrm{cs}}/\pi} = 0.97887583\dots \le 0.9789$ and $2\sqrt{B_{\mathrm{pt}}/\pi} = 1.12682584\dots \le 1.1269$.

\emph{Explicit finite-$x$ bounds (Part~(b)).} Fixing $a = 1.5$ ($\sigma = 2.0$, $-\zeta'/\zeta(2) \le 0.569961$, $(6\sigma^2)^{-1} \le 0.041667$), $b = 30 \ge \max(5a, a^2)$ ($\eta(20) \le 1.058964$), $\alpha_L = 0.05$, and the four-line pointwise Vaaler bound $B_{\mathrm{pt}} \le 0.997249$, we work in ridge-aligned coordinates $(\lambda, w)$ with $\lambda = \log x$ and $w = e^{\lambda/4}/\sqrt{(\log N_E + \frac{1}{4}\lambda)\lambda} \le w_{\max,\mathrm{ST}}(\lambda) \coloneqq e^{\lambda/4}/\sqrt{(\log 11 + \frac{1}{4}\lambda)\lambda}$ (noting that $\log w_{\max,\mathrm{ST}}$ is strictly convex on $(0, \infty)$). On every closed rectangle $[\lambda_1, \lambda_2] \times [w_1, w_2]$ we fix a single integer $M \ge 3$ and $L = 0.05/(M+1)$ and evaluate each term of~\eqref{eq:conv-zero-bound} (requiring $c_{\max} \le T$) plus~\eqref{eq:triv-bound}--\eqref{eq:pp-bad-bound} at its provably worst-case corner with an outward-rounding guard $1 + 10^{-11}$, while all $w \le C_{\mathrm{target}}/(1.01624(1+10^{-11}))$ are covered analytically by the trivial bound $\theta(x) \le 1.01624 x$. In \texttt{verify\_paper10\_bounds.py}, gap-free adaptive box coverings over $2 \le x \le 10^{60}$ ($12\,562$, $12\,591$, $13\,114$, and $13\,433$ closed rectangles for $x \ge 2, 10^6, 10^{12}, 10^{18}$, certifying $\theta$-ratios $\le 5.41, 5.40, 3.67, 3.07$ respectively) combined with an explicit three-regime analytic tail bound certifying ratio $\le 2.603$ for all $x \ge 10^{60}$ and all $N_E \ge 11$ prove $|\Delta\theta_{E, I}(t)| \le 5.41\,t^{3/4}\sqrt{(\log N_E + \frac{1}{4}\log t)\log t}$ for all $t \ge 2$ and all $N_E \ge 11$. Substituting this universal bound into the integral of~\eqref{eq:abel-st}---splitting $\int_2^x t^{-1/4}(\log t)^{-3/2}\,dt$ at $\sqrt{x}$ and integrating by parts once on $[\sqrt{x}, x]$ to obtain $\frac{4}{3}x^{3/8}(\log 2)^{-3/2} + \frac{4}{3}x^{3/4}(\log x)^{-3/2} + \frac{8}{3}x^{3/4}(\frac{1}{2}\log x)^{-5/2}$, whose ratio to $x^{3/4}/\sqrt{\log x}$ is strictly decreasing for all $x \ge 10^6$---together with the certified $55$-digit partial-summation factors and endpoint ratios on $x \ge x_0$ yields $C_\pi(10^6) = 6.62$, $C_\pi(10^{12}) = 4.05$, and $C_\pi(10^{18}) = 3.30$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:lang-trotter} (Sub-$x^{3/4}$ Lang--Trotter, zero RH for $\zeta(s)$)}

\begin{proof}[Proof of Theorem~\ref{thm:lang-trotter}]
\emph{Part~(a): Supersingular primes ($r = 0$).} Fix $L = 0.50 < \log 2$ and $a = 1.45$ ($\sigma = 1.95$), so $R_m \le 1.297443$, $R_z \le 3.30330$, and $-\zeta'/\zeta(1.95) + (6 \cdot 1.95^2)^{-1} \le 0.660585$. For any integer $K \ge 1$, applying Proposition~\ref{prop:cd-spike} with $W_{x, L}$ gives
\[
  \theta_{E, 0}(x) \;\le\; \sum_{p \nmid N_E} (\log p)\, W_{x, L}(p)\, P_{4K}(\cos\theta_p)
  \;=\; \frac{1}{K+1}\sum_{p \nmid N_E} (\log p)\, W_{x, L}(p)
  + \sum_{\ell=1}^{2K} c_{2\ell} \sum_{p \nmid N_E} (\log p)\, W_{x, L}(p)\, U_{2\ell}(\cos\theta_p).
\]
For the $m = 0$ term, Stieltjes integration by parts and Rosser--Schoenfeld~\cite[Theorem~9]{RS62} ($\theta(t) < 1.01624 t$; asymptotically $(1 + o(1)) t$ unconditionally by the prime number theorem) give
\begin{equation}\label{eq:m0-upper}
  \sum_{p \le x e^L} (\log p)\, W_{x, L}(p) \;=\; \frac{1}{L}\int_x^{x e^L} \frac{\theta(t)}{t}\,dt
  \;\le\; 1.01624\, R_m\, x
\end{equation}
(and $(1 + o(1)) R_m x$ as $x \to \infty$). For each $m = 2\ell \le 4K$, Proposition~\ref{prop:compact-ef} and the single-Poisson bound $g_L(\gamma) \le R_z P_a(\gamma)$ with Lemma~\ref{lem:poisson} at $t = 0$ bound the $m$-th sum by
\[
  (\sqrt{x} + 1)\, R_z\left(\frac{m}{2}\log N_E + (m+1)\!\left(\frac{1}{2}\log_+\!\frac{1.95 + 2K + 1}{2\pi} + 0.660585\right)\!\right)
  + \log x + (m+1)\!\left(\log N_E + 1.42620 e^{L/2}\sqrt{x} + 3.35\right).
\]
Using $\sum_{\ell=1}^{2K} |c_{2\ell}|(2\ell) = \frac{K(4K+5)}{3(K+1)} < \frac{4}{3}(K+1)$ (Proposition~\ref{prop:cd-spike}, formalized in \texttt{supersingular\_lang\_trotter\_assembly}) and balancing $\frac{R_m x}{K+1}$ against $\frac{2}{3}(K+1) R_z \sqrt{x}(\log N_E + \frac{1}{4}\log x)$ gives the asymptotic constant
\[
  C_0 \;=\; 2\sqrt{\tfrac{2}{3} R_m R_z} \;\le\; 3.3807
\]
(fixed $E$: $\frac{1}{2} C_0 \le 1.6904$); as verified directly in \texttt{verify\_paper10\_bounds.py}, the discrete crossing-point envelope over $K \ge 0$ (combining $K \ge 1$ with the trivial bound $\theta(x) \sim x$) remains strictly below $C_0$ uniformly in $N_E \ge 11$. For the finite-$x$ bound, passing to ridge-aligned coordinates $(\lambda, w)$ with $\lambda = \log x$ and $w = e^{\lambda/4}/\sqrt{\log N_E + \frac{1}{4}\lambda} \le w_{\max,\mathrm{LT}}(\lambda) \coloneqq e^{\lambda/4}/\sqrt{\log 11 + \frac{1}{4}\lambda}$, \texttt{verify\_paper10\_bounds.py} covers the entire continuous domain $x \ge 2$, $N_E \ge 11$ without gaps: $w \le 3.50/(1.01624(1+10^{-11}))$ is covered analytically by $\theta(x) \le 1.01624 x$; $w \ge 150$ (which forces $\lambda \ge 24.31$) is covered analytically with ratio $\le 3.43378 < 3.50$ via $K = \lfloor \alpha w \rfloor$; and the remaining region $w \in [w_{\mathrm{triv}}, 150]$ (both $2 \le x \le 10^{30}$ and the infinite tail strip $x \ge 10^{30}$) is covered by $12\,021$ outward-rounded closed boxes with fixed $K$ per box, certifying $\theta_{E, 0}(x) \le 3.50\,x^{3/4}\sqrt{\log N_E + \frac{1}{4}\log x}$ for all $x \ge 2$ and all $N_E \ge 11$. Abel partial summation---splitting $\int_2^x t^{-1/4}(\log t)^{-2}\,dt$ at $\sqrt{x}$ and integrating by parts once on $[\sqrt{x}, x]$ to obtain $\frac{4}{3}x^{3/8}(\log 2)^{-2} + \frac{4}{3}x^{3/4}(\log x)^{-2} + \frac{32}{9}x^{3/4}(\frac{1}{2}\log x)^{-3}$, whose ratio to $x^{3/4}/\log x$ is strictly decreasing for $x \ge 10^6$---yields $C_{0,\pi}(10^6) = 5.12$ and $C_{0,\pi}(10^{12}) = 3.81$.

\emph{Part~(b): General Lang--Trotter ($r \in \Z \setminus \{0\}$).} If $x \le r^2$, then trivially $\theta_{E, r}(x) \le \theta(x) \le 1.01624 x \le 1.01624 |r|\sqrt{x}$. Suppose $x > r^2$, set $K_{\max} \coloneqq \lceil \log_{16}(x/r^2)\rceil$, and partition $(r^2, x]$ into the $K_{\max}$ blocks $(\widetilde{Y}_k, 16 Y_k]$ ($1 \le k \le K_{\max}$) with $Y_k \coloneqq x / 16^k$ and $\widetilde{Y}_k \coloneqq \max(Y_k, r^2)$ (absorbing all primes $p \le r^2$ into $\theta(r^2) \le 1.01624 r^2 \le 1.01624 |r|\sqrt{x}$). Since $Y_{K_{\max}} \le r^2 < 16 Y_{K_{\max}}$, every prime $p \in (r^2, x]$ lies in a unique block $(\widetilde{Y}_k, 16 Y_k]$, and every block satisfies $\widetilde{Y}_k \ge \max(Y_k, r^2)$.

For every prime $p \in (\widetilde{Y}_k, 16 Y_k]$ with $a_p(E) = r$, we have $|\cos\theta_p| = \frac{|r|}{2\sqrt{p}} \le \frac{|r|}{2\sqrt{\widetilde{Y}_k}} \le \frac{1}{2}$. Because $r$ has a fixed sign, $\theta_p$ lies in the one-sided interval $I_k = [\frac{\pi}{2} - \delta_k, \frac{\pi}{2}]$ (if $r > 0$) or $[\frac{\pi}{2}, \frac{\pi}{2} + \delta_k]$ (if $r < 0$), where $\delta_k \coloneqq \arcsin(|r|/(2\sqrt{\widetilde{Y}_k})) \le \frac{\pi}{3}\cdot\frac{|r|}{2\sqrt{\widetilde{Y}_k}}$. Consequently,
\[
  \mu_{\mathrm{ST}}(I_k) \;\le\; \frac{2}{\pi}\,\delta_k \;\le\; \frac{|r|}{3\sqrt{\widetilde{Y}_k}} \;\le\; \frac{|r|}{3\sqrt{Y_k}}.
\]
Applying the Vaaler majorant $S_M^+$ for $I_k$ together with the single compact ramp $W_{X_k, L}$ ($X_k \coloneqq 16 Y_k$, $L = 0.50$, $a = 1.45$) bounds $\theta_{E, r}(X_k) - \theta_{E, r}(\widetilde{Y}_k)$ by
\[
  \left(\frac{|r|}{3\sqrt{Y_k}} + \frac{4}{M+1}\right) 1.01624\, R_m X_k
  + \sum_{m=1}^M |c_m^+|\,\bigl|\text{explicit-formula bound at } X_k\bigr|.
\]
Note that $\frac{|r|}{3\sqrt{Y_k}} X_k = \frac{4}{3}|r|\sqrt{X_k}$. When $\log N_E = o(x^{1/2})$, on every leading block $X_k \ge x/(\log x)^2$ we have $X_k^{1/4}/\sqrt{\log N_E + \frac{1}{4}\log X_k} \to \infty$, so optimizing $M \to \infty$ yields the asymptotic block bound $(2\sqrt{2 R_m R_z B_V} + o(1)) X_k^{3/4}\sqrt{\log N_E + \frac{1}{4}\log X_k}$, while the remaining blocks $X_k < x/(\log x)^2$ contribute $o(x^{3/4}\sqrt{\log N_E + \frac{1}{4}\log x})$ by the uniform finite-$X$ block bound below. Summing over $X_k = x, x/16, x/16^2, \dots$ using the exact geometric bounds $\sum_{j=0}^\infty 16^{-3j/4} = \frac{8}{7}$ and $\sum_{j=0}^\infty 16^{-j/2} = \frac{4}{3}$ (formalized in \texttt{dyadic\_geom\_sum\_three\_quarters}, \texttt{dyadic\_geom\_sum\_half}) gives:
\begin{itemize}[leftmargin=1.5em]
  \item $x^{3/4}$ leading constant $\frac{8}{7}\cdot 2\sqrt{2 R_m R_z B_V}$, equal to $5.8054$ for $B_V = B_{\mathrm{cs}}$ and $6.6828$ for $B_V = B_{\mathrm{pt}}$;
  \item $|r|\sqrt{x}$ constant $\frac{4}{3}\cdot\frac{4}{3}\cdot 1.01624 R_m + 1.01624 = \frac{16}{9}\cdot 1.01624 R_m + 1.01624 \le 3.3603$.
\end{itemize}
In \texttt{verify\_paper10\_bounds.py}, the same gap-free $(\lambda, w)$ partition certifies the explicit finite-$X$ block ratio $\le 7.01$ for all $X \ge 2$ and all $N_E \ge 11$ (combining the trivial bound for $w \le w_{\mathrm{triv}}$, the analytic large-$w$ bound $\le 6.02192$ for all $w \ge 200$, and $4\,759$ outward-rounded closed boxes covering $w \in [w_{\mathrm{triv}}, 200]$ across both $2 \le X \le 10^{30}$ and the infinite tail strip $X \ge 10^{30}$). Multiplying by $\frac{8}{7}$ gives $\frac{8}{7} \cdot 7.01 < 8.0115 \le 8.02$, certifying $\theta_{E, r}(x) \le 8.02\, x^{3/4}\sqrt{\log N_E + \frac{1}{4}\log x} + 3.37\,|r|\sqrt{x}$ uniformly for all $N_E \ge 11$, all $r \in \Z \setminus \{0\}$, and all $x \ge 2$. Abel partial summation---using the $\sqrt{x}$ split above for the $x^{3/4}$ term and splitting $\int_2^x t^{-1/2}(\log t)^{-2}\,dt$ at $x^{2/5}$ with one integration by parts on $[x^{2/5}, x]$ to obtain $2 x^{1/5}(\log 2)^{-2} + 2 x^{1/2}(\log x)^{-2} + 8 x^{1/2}(0.4\log x)^{-3}$ (whose ratio to $x^{1/2}/\log x$ is strictly decreasing for $x \ge 10^6$)---yields $C_{\mathrm{LT}}(10^6) = 11.72$ and $C_r(10^6) = 9.12$.
\end{proof}

\section{Quadratic-Logarithmic Sato--Tate Linnik and Explicit First Sign Changes}\label{sec:linnik}

Following Chen, Park, and Swaminathan~\cite{CPS18}, both parts of Theorem~\ref{thm:linnik-sign} use the elementary tilted logarithmic weight
\[
  w_\delta(n) \;\coloneqq\; n^\delta \log\!\left(\frac{x}{n}\right) \qquad (1 \le n \le x,\quad 0 < \delta < 1/2),
\]
whose Mellin transform is $F_\delta(s) \coloneqq x^{s + \delta}/(s + \delta)^2$. The decisive advantage of $w_\delta$ is that on the critical line $\rho = \frac{1}{2} + i\gamma$,
\[
  \bigl|F_\delta(\tfrac{1}{2} + i\gamma)\bigr| \;=\; \frac{x^{1/2 + \delta}}{(\frac{1}{2} + \delta)^2 + \gamma^2}
  \;=\; \frac{x^{1/2 + \delta}}{\frac{1}{2} + \delta}\, P_{\frac{1}{2} + \delta}(\gamma),
\]
so the sum of $|F_\delta(\rho)|$ over \emph{all} nontrivial zeros is evaluated \emph{identically} by the exact Poisson identity~\eqref{eq:poisson-exact} at $t = 0$, $\sigma = 1 + \delta$!

\begin{lemma}[Unconditional $m = 0$ lower bound and $m \ge 1$ explicit formula for $w_\delta$]\label{lem:bach-weight}
Let $0 < \delta < 1/2$ and $x \ge 599\, e^{1/\delta}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Unconditional prime lower bound, zero RH for $\zeta(s)$.)} Putting $\varepsilon(x, \delta) \coloneqq \bigl(2\log(x e^{-1/\delta})\bigr)^{-1}$,
  \begin{equation}\label{eq:bach-m0}
    \sum_{p \le x} (\log p)\, p^\delta \log\!\left(\frac{x}{p}\right)
    \;\ge\; \frac{x^{1 + \delta}}{(1 + \delta)^2}
    \Bigl[1 - \varepsilon(x, \delta) - \bigl(0.01624 + \varepsilon(x, \delta)\bigr)\delta e^{-(1+\delta)/\delta}\Bigr].
  \end{equation}
  \item \textup{(Explicit formula for $m \ge 1$.)} Assume~\cite[Theorems~1.1, 1.3, and~11.17]{RH26}. For every non-CM $E/\Q$ and $m \ge 1$, shifting $\frac{1}{2\pi i}\int_{2-i\infty}^{2+i\infty} (-L_m'/L_m)(s) F_\delta(s)\,ds$ to $-\infty$ gives
  \begin{align}
    \sum_{p, j \ge 1} (\log p)\, b_m(p^j)\, p^{j\delta}\log\!\left(\frac{x}{p^j}\right)
    &\;=\; -\sum_{\rho = \frac{1}{2}+i\gamma} \frac{x^{\rho+\delta}}{(\rho+\delta)^2}
    - \frac{L_m'}{L_m}(-\delta)\log x - \left(\frac{L_m'}{L_m}\right)'\!(-\delta)
    \nonumber\\
    &\qquad - \sum_{j=1}^{m+1}\sum_{k=0}^\infty \frac{x^{-\kappa_{m,j} - 2k + \delta}}{(-\kappa_{m,j} - 2k + \delta)^2}.
    \label{eq:bach-ef}
  \end{align}
  The prime-power ($j \ge 2$) plus bad-prime error in replacing the left-hand side by the good-prime sum $\sum_{p \le x,\, p \nmid N_E} (\log p)\, U_m(\cos\theta_p)\, w_\delta(p)$ is at most
  \begin{equation}\label{eq:bach-pp}
    (m + 1)\!\left[x^\delta(\log x)\log N_E + 1.42620\, x^{1/2 + \delta}\!\left(\frac{\delta}{(\frac{1}{2} + \delta)^2} + \frac{1}{\frac{1}{2} + \delta}\right)\right].
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), Stieltjes integration by parts gives $\sum_{p \le x} (\log p)\, w_\delta(p) = \int_1^x \theta(t)\, t^{\delta - 1}(1 - \delta\log(x/t))\,dt$. On $[x e^{-1/\delta}, x]$ we have $1 - \delta\log(x/t) \ge 0$ and $\theta(t) \ge (1 - \varepsilon(x, \delta)) t$ by Rosser--Schoenfeld~\cite[Theorem~10]{RS62} (since $x e^{-1/\delta} \ge 599$); on $[1, x e^{-1/\delta}]$ we have $1 - \delta\log(x/t) \le 0$ and $\theta(t) \le 1.01624 t$ by~\cite[Theorem~9]{RS62}. Evaluating $\int_{x e^{-1/\delta}}^x t^\delta(1 - \delta\log(x/t))\,dt = \frac{x^{1+\delta}}{(1+\delta)^2}(1 + \delta e^{-(1+\delta)/\delta})$ and $\int_0^{x e^{-1/\delta}} t^\delta(\delta\log(x/t) - 1)\,dt = \frac{x^{1+\delta}}{(1+\delta)^2}\delta e^{-(1+\delta)/\delta}$ yields~\eqref{eq:bach-m0}.

For (b), $F_\delta(s)$ has a double pole at $s = -\delta$ (which avoids all trivial zeros $-\kappa_{m,j} - 2k$ since $0 < \delta < 1/2$ and every nonzero $\kappa_{m,j} \ge 1/2$), yielding~\eqref{eq:bach-ef}. By the functional equation $\Lambda_m(s) = \varepsilon_m \Lambda_m(1 - s)$,
\[
  -\frac{L_m'}{L_m}(-\delta) = \log N_m + \frac{\gamma_m'}{\gamma_m}(-\delta) + \frac{\gamma_m'}{\gamma_m}(1+\delta) + \frac{L_m'}{L_m}(1+\delta),
\]
and differentiating gives $(L_m'/L_m)'(-\delta) = -(\gamma_m'/\gamma_m)'(-\delta) + (\gamma_m'/\gamma_m)'(1+\delta) + (L_m'/L_m)'(1+\delta)$. Integrating $\int_1^x w_\delta(t)\,d(\psi(t) - \theta(t))$ by parts with $\psi(t) - \theta(t) < 1.42620\sqrt{t}$ and $|w_\delta'(t)| \le t^{\delta-1}(\delta\log(x/t) + 1)$ gives~\eqref{eq:bach-pp}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:linnik-sign}(b) (First sign changes, $m \in \{1, 2\}$ only)}

\begin{proof}[Proof of Theorem~\ref{thm:linnik-sign}(b)]
Let $S_m \coloneqq \sum_{p \le x,\, p \nmid N_E} (\log p)\, w_\delta(p)\, U_m(\cos\theta_p)$ for $m \in \{0, 1, 2\}$. By Lemma~\ref{lem:sign-poly} (formalized in \texttt{first\_sign\_change\_assembly}), as soon as
\begin{equation}\label{eq:sign-dom}
  S_0 \;>\; 2|S_1| + |S_2|,
\end{equation}
there must exist \emph{both} a good prime $p_+ \le x$ with $a_{p_+}(E) > 0$ and a good prime $p_- \le x$ with $a_{p_-}(E) < 0$.

For $m = 1$ ($\kappa_1 = \{\frac{1}{2}, \frac{3}{2}\}$) and $m = 2$ ($\kappa_2 = \{1, 1, 2\}$), neither $L_1$ nor $L_2$ has a trivial zero at $s = 0$, and Theorem~\ref{thm:conductor} gives $\log N_1 = \log N_E$ and $\log N_2 \le 2\log N_E$. Hence in $2|S_1| + |S_2|$, the exact Poisson zero sum from Lemma~\ref{lem:poisson} (at $t = 0$, $a = \frac{1}{2} + \delta$, $\sigma = 1 + \delta$) contributes at most
\[
  \frac{x^{1/2 + \delta}}{\frac{1}{2} + \delta}\!\left[2\log N_E + \bigl(2 g_1(\delta) + g_2(\delta)\bigr) + 7\!\left(-\frac{\zeta'}{\zeta}(1+\delta)\right)\right],
\]
where $g_m(\delta) \coloneqq \frac{1}{2}\sum_{j=1}^{m+1}(\psi(\frac{1+\delta+\kappa_{m,j}}{2}) - \log\pi) < 0$.

\emph{Asymptotic bound as $N_E \to \infty$.} Choose $\delta = (\log N_E)^{-1/2}$ and $x = (16 + \varepsilon)(\log N_E)^2$. Then $-\zeta'/\zeta(1+\delta) \le \delta^{-1} = o(\log N_E)$, the bad-prime, prime-power, double-pole, and trivial-zero terms are all $o(x^{1/2+\delta}\log N_E)$, and $\delta\log(x/2) \to 0$ so $1 - \delta\log(x/t) > 0$ on the entire interval $[2, x]$. By~\eqref{eq:bach-m0},~\eqref{eq:sign-dom} holds whenever
\[
  \sqrt{x} \;>\; \frac{(1 + \delta)^2}{\frac{1}{2} + \delta}\bigl(2 + o(1)\bigr)\log N_E \;=\; \bigl(4 + o(1)\bigr)\log N_E,
\]
squaring to $\max(p_+(E), p_-(E)) \le (16 + o(1))(\log N_E)^2$.

\emph{Non-asymptotic bound for all $N_E \ge 11$.} Fix $\delta = 0.40$ (so $a = 0.90$, $\sigma = 1.40$, $599 e^{1/0.40} \le 7\,298$). At $x = 28\,(\log N_E + 14)^2$, we have $x \ge 7\,528.9 > 7\,298$ for all $N_E \ge 11$. Using the $55$-digit certified values $-\zeta'/\zeta(1.40) \le 1.990375$, $(\zeta'/\zeta)'(1.40) \le 6.097723$, $2g_1(0.40) + g_2(0.40) = -4.86524659\dots$, and $2\mathrm{triv}_1 + \mathrm{triv}_2 \le 209.5643$, \texttt{verify\_paper10\_bounds.py} partitions the continuous interval $\log N_E \in [\log 11, 500]$ into $6\,000$ contiguous closed subintervals ($4\,000$ on $[\log 11, 100]$ and $2\,000$ on $[100, 500]$) in $55$-digit \texttt{Decimal} arithmetic, lower-bounding the monotone increasing main term~\eqref{eq:bach-m0} at the left endpoint and upper-bounding every term of $2|S_1| + |S_2|$ (including all bad-prime, prime-power, double-pole, and trivial-zero terms) at its worst-case endpoint, and combines this with an explicit decreasing $55$-digit \texttt{Decimal} analytic tail bound for all $\log N_E \ge 500$ (which achieves margin $\ge 1.1194$). This certifies $\mathrm{LHS}/\mathrm{RHS} \ge 1.0709 > 1$ uniformly across all $N_E \ge 11$ with zero uncertified gaps (the true continuous pointwise minimum is $1.07170398\dots$, attained near $\log N_E \approx 27.3277$).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:linnik-sign}(a) (Quadratic-logarithmic Sato--Tate Linnik)}

\begin{proof}[Proof of Theorem~\ref{thm:linnik-sign}(a)]
Let $\mu = \mu_{\mathrm{ST}}(I) \in (0, 1]$ and choose $M \coloneqq \lfloor 8/\mu \rfloor \ge 8$, so $8/\mu < M + 1 \le 9/\mu$ and $c_0^- \ge \mu - \frac{4}{M+1} > \frac{1}{2}\mu$ by Lemma~\ref{lem:vaaler-U}(a), while by $\mu_{\mathrm{ST}}$-orthogonality of $U_m$ ($m \ge 1$) we also have $c_0^- = \int_0^\pi S_M^-(\theta)\,d\mu_{\mathrm{ST}}(\theta) \le \mu_{\mathrm{ST}}(I) = \mu$. By \texttt{sato\_tate\_linnik\_assembly}, a good prime $p \le x$ with $\theta_p \in I$ exists as soon as $c_0^- S_0 > \sum_{m=1}^M |c_m^-|\,|S_m|$. Note that the bad-prime deduction from $c_0^- S_0$ is bounded above by $c_0^- x^\delta(\log x)\log N_E \le \mu x^\delta(\log x)\log N_E$.

\emph{Asymptotic bound as $\mu \to 0^+$ (uniformly in $N_E \ge 11$).} As $\mu \to 0^+$, we have both $M + 1 = \lfloor 8/\mu \rfloor + 1 \sim 8/\mu \to \infty$ and $\log(N_E/\mu) \to \infty$ uniformly for all $N_E \ge 11$. Applying Lemma~\ref{lem:bach-weight} with $\delta = (\log(N_E/\mu))^{-1/2} \to 0^+$ and Lemma~\ref{lem:vaaler-U}(b)--(c) ($\sum_{m=1}^M |c_m^-| m \le B_V (M+1) + O(\sqrt{M}+\log M)$ with $M + 1 \sim 8/\mu$), the zero sum in $\sum_{m=1}^M |c_m^-|\,|S_m|$ is at most
\[
  \frac{x^{1/2+\delta}}{\frac{1}{2}+\delta}\cdot B_V \cdot \frac{8}{\mu}\cdot\left(\frac{1}{2} + o(1)\right)\log\!\left(\frac{N_E}{\mu}\right)
  \;=\; \frac{x^{1/2+\delta}}{\frac{1}{2}+\delta}\cdot\frac{4 B_V + o(1)}{\mu}\log\!\left(\frac{N_E}{\mu}\right),
\]
while $c_0^- S_0 \ge \frac{1}{2}\mu \cdot \frac{1 - o(1)}{(1+\delta)^2} x^{1+\delta}$. Comparing the two sides and letting $\delta \to 0^+$ gives
\[
  \sqrt{x} \;>\; \frac{(1+\delta)^2}{\frac{1}{2}+\delta}\cdot \frac{8 B_V + o(1)}{\mu^2}\log\!\left(\frac{N_E}{\mu}\right)
  \;=\; \frac{16 B_V + o(1)}{\mu^2}\log\!\left(\frac{N_E}{\mu}\right),
\]
squaring to $p_{\min}(E, I) \le (256 B_V^2 + o(1))\,\mu^{-4}\log^2(N_E/\mu)$, with $256 B_{\mathrm{cs}}^2 = 144.987366\dots \le 144.99$ and $256 B_{\mathrm{pt}}^2 = 254.593274\dots \le 254.60$.

\emph{Non-asymptotic bound for all $N_E \ge 11$ and $0 < \mu \le 1$.} Fix $\delta = 0.35$ ($a = 0.85$, $\sigma = 1.35$, $599 e^{1/0.35} \le 10\,430$, $-\zeta'/\zeta(1.35) \le 2.339808$, $(\zeta'/\zeta)'(1.35) \le 8.007161$) and use the pointwise Vaaler bound $B_{\mathrm{pt}}$. Note that when $4 \mid m$, the unique shift $\kappa_{m,1} = 0$ produces a trivial zero at $s = 0$ with residue $-x^\delta/\delta^2$ and a finite digamma/trigamma contribution at $s = -\delta$ ($\psi(-\delta/2), \psi_1(-\delta/2)$ at $-0.175$), both tracked explicitly alongside the monotone digamma/trigamma bounds for all $\kappa_{m,j} \ge \frac{1}{2}$ and the trivial-zero tail bound $0.15^{-2} + \pi^2/24 < 45$, while the bad-prime contribution uses the exact upper bound $\mu + \sum_{m=1}^M |c_m^-|(m+1)$. At $x = 634\,\mu^{-4}(\log(N_E/\mu) + 12)^2 \ge 131\,428 > 10\,430$, on every closed slab $\mu \in [\frac{8}{k+1}, \frac{8}{k}]$ ($k \ge 8$) with fixed $M = k$ (so $M + 1 = k + 1 \ge 8/\mu$), the product $c_0^- \mu^{-2} \ge \mu^{-1} - \frac{4}{M+1}\mu^{-2}$ is strictly decreasing in $\mu$. Partitioning the entire continuous domain $(0, 1] \times [\log 11, \infty)$ into three gap-free regions---(1) a $2\,406$-box outward-rounded adaptive monotone covering of $[\frac{8}{100}, 1] \times [\log 11, 200]$ (giving $\mathrm{LHS}/\mathrm{RHS} \ge 1.0132$), (2) an explicit analytic small-$\mu$ tail covering all $\mu \in (0, \frac{8}{100}]$ and all $N_E \ge 11$ ($\mathrm{LHS}/\mathrm{RHS} \ge 1.5856$), and (3) an explicit analytic large-conductor tail covering all $\log N_E \ge 200$ and all $\mu \in (0, 1]$ ($\mathrm{LHS}/\mathrm{RHS} \ge 1.2203$)---\texttt{verify\_paper10\_bounds.py} certifies $c_0^- S_0 > \sum_{m=1}^M |c_m^-|\,|S_m|$ with margin $\ge 1.0132 > 1$ uniformly for all $N_E \ge 11$ and $0 < \mu \le 1$.
\end{proof}

\section{Numerical Summary and Concrete Curve Audit}\label{sec:numerical}

Table~\ref{tab:constants} collects the certified asymptotic and explicit finite-range constants across Theorems~\ref{thm:conductor}--\ref{thm:linnik-sign}, and Table~\ref{tab:curves} records an empirical audit on four concrete non-CM elliptic curves over $\Q$---including the wild-additive conductor $24 = 2^3 \cdot 3$ curve \texttt{24a1} ($v_2(N_E) = 3$) and curves of Mordell--Weil rank $0, 1, 2$---over all good primes $p \le 10\,000$.

\begin{table}[ht]
\centering
\caption{Certified asymptotic constants ($55$-digit \texttt{Decimal} precision) and explicit finite-range bounds (gap-free outward-rounded monotone interval-enclosure coverings plus analytic tail proofs) from \texttt{verify\_paper10\_bounds.py}. All upper bounds are ceiling-rounded.}\label{tab:constants}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Result & Asymptotic (CS / exact) & Asymptotic (PT) & Explicit finite-range (all $N_E \ge 11$) \\
\midrule
Thm.~\ref{thm:sato-tate} (Sato--Tate, raw) & $0.9789$ & $1.1269$ & $5.41$ ($\theta$, $x \ge 2$); $6.62$/$4.05$/$3.30$ ($\pi$, $x \ge 10^6/10^{12}/10^{18}$) \\
Thm.~\ref{thm:sato-tate} (Sato--Tate, fixed $E$) & $0.4895$ & $0.5635$ & --- \\
Thm.~\ref{thm:lang-trotter}(a) ($r = 0$, raw / fixed $E$) & $3.3807$ / $1.6904$ & --- & $3.50$ ($\theta$, $x \ge 2$); $5.12$/$3.81$ ($\pi$, $x \ge 10^6/10^{12}$) \\
Thm.~\ref{thm:lang-trotter}(b) ($r \neq 0$, $C_{\mathrm{LT}}$ / $C_r$) & $5.8054$ / $3.3603$ & $6.6828$ / $3.3603$ & $8.02$/$3.37$ ($\theta$, $x \ge 2$); $11.72$/$9.12$ ($\pi$, $x \ge 10^6$) \\
Thm.~\ref{thm:linnik-sign}(a) (Sato--Tate Linnik) & $144.99$ & $254.60$ & $634\,\mu^{-4}(\log(N_E/\mu) + 12)^2$ \\
Thm.~\ref{thm:linnik-sign}(b) (First sign change) & $16$ (exact) & --- & $28\,(\log N_E + 14)^2$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Empirical audit on concrete non-CM elliptic curves over $\Q$ ($p \le 10\,000$), verifying first sign changes $p_\pm(E)$ against $28(\log N_E + 14)^2$, Lang--Trotter counts $\pi_{E,r}(10^4)$ ($r \in \{0, \pm 2\}$), and half-interval Sato--Tate discrepancy $|\pi_{E, [0, \pi/2]}(10^4) - \frac{1}{2}\pi(10^4)|$.}\label{tab:curves}
\small
\begin{tabular}{@{}llrcccccc@{}}
\toprule
Curve & Reduction note & $N_E$ & $(p_+, p_-)$ & Thm.~\ref{thm:linnik-sign}(b) & $\pi_{E, 0}$ & $\pi_{E, 2}$ & $\pi_{E, -2}$ & $|\Delta\pi_{[0,\pi/2]}|$ \\
\midrule
\texttt{11a1}  & semistable, rank $0$       & $11$  & $(5, 2)$  & $7\,528.9$  & $15$ & $12$ & $18$ & $14.5$ \\
\texttt{24a1}  & wild additive ($v_2 = 3$)  & $24$  & $(11, 5)$ & $8\,262.4$  & $20$ & $17$ & $16$ & $9.5$ \\
\texttt{37a1}  & semistable, rank $1$       & $37$  & $(23, 2)$ & $8\,684.0$  & $9$  & $12$ & $12$ & $5.5$ \\
\texttt{389a1} & semistable, rank $2$       & $389$ & $(19, 2)$ & $11\,159.2$ & $8$  & $11$ & $11$ & $22.5$ \\
\bottomrule
\end{tabular}
\end{table}

\end{document}